\documentclass[11pt,reqno]{amsart}
\usepackage[hmargin=1in,vmargin=0.94in]{geometry}
\usepackage{amsmath,amssymb,mathtools,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{float}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Counterexamples to uniqueness from the surface areas of central sections},pdfauthor={Dmitry Ryabogin, Kateryna Tatarko, Vladyslav Yaskin and Artem Zvavitch}}
\newcommand{\R}{\mathbb R}
\newcommand{\Gr}{\operatorname{Gr}}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}\newtheorem{proposition}[theorem]{Proposition}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\title[Counterexamples for central sections]{Counterexamples to uniqueness from the surface areas of central sections}
\author{Dmitry Ryabogin}\address{Department of Mathematical Sciences, Kent State University, Kent, OH 44242, USA}
\author{Kateryna Tatarko}\address{Department of Pure Mathematics, University of Waterloo, Waterloo, Ontario N2L 3G1, Canada}
\author{Vladyslav Yaskin}\address{Department of Mathematical and Statistical Sciences, University of Alberta, Edmonton, Alberta T6G 2G1, Canada}
\author{Artem Zvavitch}\address{Department of Mathematical Sciences, Kent State University, Kent, OH 44242, USA}
\thanks{D.R. and A.Z. were supported in part by the U.S. National Science Foundation under Grants DMS-2247771 and DMS-2604412. K.T. and V.Y. were supported in part by NSERC}

\thanks{Part of this work was carried out while the authors were participating in the Oberwolfach Research Fellows program. They gratefully acknowledge the institute's support and hospitality.}
\date{}

\begin{document}
\begin{abstract}
Let $K$ and $L$ be two origin-symmetric convex bodies in $\R^n$,
$n\ge3$. Suppose that all corresponding central hyperplane sections
of $K$ and $L$ have equal surface areas. Does it follow that $K=L$?
In a companion paper we give an affirmative answer when $L$ is a
Euclidean ball. Here we construct two noncongruent bodies with equal
surface areas of corresponding hyperplane sections in every dimension $n\ge3$.
We also show that, even when $L$ is a ball, neither the symmetry
nor the convexity assumption on $K$ can be dropped.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
Let $K$ and $L$ be two bodies in $\R^n$, $n\ge3$, containing the
origin in their interiors. Can we conclude that $K=L$ if all their
corresponding central hyperplane sections have equal surface areas?
For origin-symmetric convex bodies see Gardner
\cite[Problem~7.6, p.~289]{Ga}.

We write $B_2^n$ for the Euclidean unit ball and
$S^{n-1}=\partial B_2^n$. For a set $A$, we denote by $|A|$ its
Hausdorff measure of the appropriate dimension. For a body $L$
in a linear subspace $H$, we denote by $\partial_H L$ its boundary
relative to $H$.

In \cite[Theorem~1 and Corollary~2]{RTYZball} we proved that if
$K$ is an origin-symmetric convex body and
\begin{equation}\label{examples:goal}
 |\partial_E(K\cap E)|=|S^{k-1}|
\end{equation}
for every $k$-dimensional linear subspace $E$ of $\R^n$, where
$2\le k\le n-1$ is fixed, then $K=B_2^n$. For $k=2$ the assumption
is that every central planar section has perimeter $2\pi$.

Our first two examples show that both assumptions on $K$ are essential.
Recall that a star body about the origin is a set of the form
\[
 K=\{tu:u\in S^{n-1},\ 0\le t\le\rho_K(u)\},
\]
where the radial function $\rho_K$ is positive and continuous.
The body is origin-symmetric if $K=-K$, or equivalently, if
$\rho_K$ is even.

\begin{theorem}\label{thm:nocenter}
Let $n\ge3$ and $2\le k\le n-1$. There is a strictly convex body
of revolution $K$ in $\R^n$ containing the origin in its interior
and satisfying \eqref{examples:goal} for every $k$-dimensional
linear subspace $E$. The body $K$ has real analytic boundary and
no center of symmetry. Its radial function can be taken arbitrarily
close to $1$ in $C^2(S^{n-1})$.
\end{theorem}

\begin{theorem}\label{thm:nonconvex}
Let $n\ge3$ and $2\le k\le n-1$. There is a nonconvex
origin-symmetric star body of revolution $K\subset B_2^n$ satisfying
\eqref{examples:goal} for every $k$-dimensional linear subspace $E$.
Its radial function is Lipschitz and can be taken arbitrarily
close to $1$ in $W^{1,\infty}(S^{n-1})$.
\end{theorem}

In both theorems the body may depend on $k$. We now keep the
assumptions of origin symmetry and convexity on both bodies.

\begin{theorem}\label{thm:pair}
For every $n\ge3$ there are two noncongruent origin-symmetric convex
bodies $K$ and $L$ in $\R^n$, neither of which is a Euclidean ball,
such that
\begin{equation}\label{comparison}
 |\partial_H(K\cap H)|=|\partial_H(L\cap H)|
\end{equation}
for every linear hyperplane $H$.
\end{theorem}

Thus the answer to Gardner's question is negative even in $\R^3$. By
\cite[Theorem~1]{RTYZball} the common value in \eqref{comparison}
must depend on $H$.

\subsection*{Background}
In $\R^3$, Theorem~\ref{thm:nocenter} answers a question of Rusu
\cite[Introduction, Problem~8]{Ru}. Without the assumption of
origin symmetry, Ryabogin and Yaskin \cite[Theorem~2.4]{RY}
constructed two noncongruent convex bodies for which all corresponding
central sections have the same intrinsic volumes. In
Theorem~\ref{thm:nocenter} one of the two bodies is prescribed to be a ball.

In $\R^3$, Howard, Nazarov, Ryabogin and Zvavitch proved uniqueness
of the ball among origin-symmetric star bodies of revolution with
$C^1$ radial functions \cite{HNRZ,GaU}. In our second example the radial function
fails to be differentiable along the rims of two caps. For two
origin-symmetric convex polytopes, Yaskin \cite{Ya} proved uniqueness
for sections of any fixed dimension $2\le k\le n-1$.

\subsection*{Outline of the proofs}
The first two examples have a common starting point. In
Section~\ref{sec:profile} we show that for a body of revolution the
difference between the surface areas of corresponding sections of $K$
and the ball can be expressed as an integral of a single function of
one variable. It suffices to make this function odd. In
Section~\ref{sec:no-center} we take a cubic. In
Section~\ref{sec:two-inward-caps} we take the zero function.
The latter choice gives two solutions, the unit ball and a body
obtained by turning two small caps of the ball inward.

The proof of Theorem~\ref{thm:pair} is independent of the first two
proofs. We study how the surface areas of the sections change when
we vary the norm of the body. At the ball this first variation is
a multiple of the spherical Radon transform. Our aim is to find a
body at which a certain determinant associated with the first
variation has sign opposite to its sign at the ball. We construct
such a body by bending the side of a long cylinder. In
Subsection~\ref{sec:exact} we use the change of sign to obtain two
bodies satisfying \eqref{comparison}.

\subsection*{Notation}
As in \cite{RTYZball}, for a Euclidean space $W$ we write $S(W)$
for its unit sphere and $\Gr_j(W)$ for the Grassmannian of its
$j$-dimensional linear subspaces. We denote by $P_E$ the orthogonal
projection onto $E$ and by $e_1,\ldots,e_n$ the coordinate unit
vectors. On each sphere $d\sigma$ denotes the orthogonally invariant
probability measure. We use $d\omega$ for ordinary surface measure,
so that $d\omega=|S^{k-1}|\,d\sigma(\omega)$ on $S(E)$ when
$\dim E=k$. On $S^0$ each point has probability $1/2$.

\section{Surface areas of sections of a body of revolution}\label{sec:profile}

Fix $2\le k\le n-1$. It is useful to recall first what happens for
the volumes of sections. By polar coordinates,
\[
 \frac{|K\cap E|}{|B_2^k|}
 =\int_{S(E)}\rho_K(u)^k\,d\sigma(u),\qquad E\in\Gr_k(\R^n).
\]
Thus, taking $\rho_K(u)^k=1+\varepsilon u_n^3$, $|\varepsilon|<1$,
we have $|K\cap E|=|B_2^k|$ for every $E$, since $u_n^3$ is odd.
We would like to use the same observation for surface areas.
The difficulty is that the integrand in the surface area formula
also depends on the subspace $E$. We first show how to remove this
dependence for bodies of revolution.

\subsection{The surface area of a section}
Consider a star body $K$ of revolution about the $x_n$-axis. Write
\begin{equation}\label{examples:profile}
 \rho_K(u)=r(\lambda u_n),\qquad u\in S^{n-1},
\end{equation}
where $\lambda>0$, $r(0)=1$ and $r$ is positive and Lipschitz on
$[-\lambda,\lambda]$. We shall first find $r$ on a suitable interval
and then choose $\lambda$.

Fix $E\in\Gr_k(\R^n)$ and put $a=\lambda|P_E e_n|$. For $u\in S(E)$
put $t=\lambda u_n$. Since $t=\lambda\langle u,P_E e_n\rangle$,
its spherical gradient on $S(E)$ is $\lambda P_E e_n-tu$. Hence
\[
 |\nabla_{S(E)}t|^2=a^2-t^2.
\]
If $a=0$, then $K\cap E=B_2^n\cap E$. Otherwise $t/a$ is a coordinate
on $S(E)$ and the density of $t$ is proportional to
$(a^2-t^2)^{(k-3)/2}$ on $(-a,a)$. Indeed, at height $x=t/a$ the
latitude has radius $\sqrt{1-x^2}$ and the element of arc length
along a meridian is $dx/\sqrt{1-x^2}$.

Put $p=r'/r$. Parametrizing the boundary of $K\cap E$ by
$u\mapsto\rho_K(u)u$ gives
\begin{equation}\label{examples:section}
\begin{aligned}
 \frac{|\partial_E(K\cap E)|}{|S^{k-1}|}
 &=\int_{S(E)}\rho_K^{k-1}
  \sqrt{1+|\nabla_{S(E)}\log\rho_K|^2}\,d\sigma(u)\\
 &=\frac{\displaystyle\int_{-a}^a(a^2-t^2)^{(k-3)/2}
  r(t)^{k-1}\sqrt{1+(a^2-t^2)p(t)^2}\,dt}
 {\displaystyle\int_{-a}^a(a^2-t^2)^{(k-3)/2}\,dt}.
\end{aligned}
\end{equation}
Indeed, the differential of the parametrization stretches a unit
tangent vector in the direction of the gradient by the factor
$\sqrt{\rho_K^2+|\nabla_{S(E)}\rho_K|^2}$ and the remaining $k-2$
orthogonal directions by $\rho_K$. The images are mutually orthogonal. If the gradient vanishes, all
lengths are multiplied by $\rho_K$.
For Lipschitz $r$ this calculation holds almost everywhere by the
area formula \cite[Ch.~3]{EG}. The density of $t$ given above shows
that the exceptional values where $r'$ does not exist have preimage
of measure zero on $S(E)$, also when $k=2$.

\subsection{An oddness condition}
Our goal is to remove $a$ from the square root in
\eqref{examples:section}. For $y\ge0$ and $p\in\R$ put
\begin{equation}\label{examples:W}
 W(y,p)=\frac{2p^2}{\pi}\int_0^{\pi/2}
       \frac{\cos^2\theta}{(1+yp^2\sin^2\theta)^{(k+1)/2}}\,d\theta .
\end{equation}
We shall use the facts that $W(y,0)=0$ and $W(0,p)=p^2/2$.

\begin{lemma}\label{lem:odd}
For $|s|\le\lambda$ put
\begin{equation}\label{examples:g}
 g(s)=\frac{r(s)^{k-1}-1}{k-1}
     +s\int_0^s r(t)^{k-1}W(s^2-t^2,p(t))\,dt .
\end{equation}
Then for every $E\in\Gr_k(\R^n)$,
\begin{equation}\label{examples:average}
 \frac{|\partial_E(K\cap E)|}{|S^{k-1}|}
 =1+(k-1)\int_{S(E)}g(\lambda u_n)\,d\sigma(u).
\end{equation}
In particular, if $g$ is odd, then \eqref{examples:goal} holds.
\end{lemma}

\begin{proof}
We explain the choice of $W$. Put $D=a^2-t^2$. We claim that for $D>0$,
\begin{equation}\label{examples:identity}
 D^{(k-3)/2}\big(\sqrt{1+Dp^2}-1\big)
 =\frac{k-1}{2}\int_0^D(D-y)^{(k-3)/2}W(y,p)\,dy .
\end{equation}
Rationalizing the left-hand side gives
$D^{(k-1)/2}p^2/(1+\sqrt{1+Dp^2})$. For $x\ge0$ we have
\begin{equation}\label{examples:angle}
 \frac{2}{\pi}\int_0^{\pi/2}\frac{\cos^2\theta}{1+x\sin^2\theta}\,d\theta
 =\frac{2}{\pi}\int_0^\infty\frac{dv}{(1+v^2)(1+(1+x)v^2)}
 =\frac1{1+\sqrt{1+x}},
\end{equation}
where we used $v=\tan\theta$ and partial fractions for $x>0$.
Also, for $c\ge0$,
\[
 \frac{D^{(k-1)/2}}{1+cD}=\frac{k-1}{2}
 \int_0^D\frac{(D-y)^{(k-3)/2}}{(1+cy)^{(k+1)/2}}\,dy ,
\]
as follows by differentiating $((D-y)/(1+cy))^{(k-1)/2}$ with
respect to $y$. Taking $x=Dp^2$ in \eqref{examples:angle} and using
the last formula with $c=p^2\sin^2\theta$ gives \eqref{examples:identity}.

Now put $y=s^2-t^2$ in \eqref{examples:identity}. For $0<t<a$
we have $t<s<a$ and $D-y=a^2-s^2$. Hence, by Fubini's theorem,
\begin{align*}
 &\int_0^a(a^2-t^2)^{(k-3)/2}r(t)^{k-1}
     \big(\sqrt{1+(a^2-t^2)p(t)^2}-1\big)\,dt\\
 &\quad=(k-1)\int_0^a r(t)^{k-1}
       \int_t^a(a^2-s^2)^{(k-3)/2}sW(s^2-t^2,p(t))\,ds\,dt\\
 &\quad=(k-1)\int_0^a(a^2-s^2)^{(k-3)/2}s
       \int_0^s r(t)^{k-1}W(s^2-t^2,p(t))\,dt\,ds .
\end{align*}
This gives the second term in \eqref{examples:g}. The first comes
from $r(s)^{k-1}-1$ in the comparison with the unit ball. On $(-a,0)$
we apply the same calculation to $r(-t)$, using that $W$ is even in
its second variable. Dividing by the denominator in
\eqref{examples:section} gives \eqref{examples:average}. When $a=0$
the identity follows from $g(0)=0$. Finally, if $g$ is odd,
the contributions of $u$ and $-u$ in \eqref{examples:average} cancel.
\end{proof}

\subsection{Recovering the radial function}
We now prescribe $g$ and solve \eqref{examples:g} for $r$.
For Theorem~\ref{thm:nocenter} we take $g(s)=s^3$ near zero.
The choice of a cubic will keep the tangent planes at the equator
unchanged. For Theorem~\ref{thm:nonconvex} we want $r$ to be even.
Then $g$ is also even, so we take $g=0$. One solution is $r\equiv1$.
We shall keep $r=1$ on $[-1,1]$ and find a different solution for
$s>1$, which we then extend by symmetry.

Let $b=0$ in the first case and $b=1$ in the second. In both cases
$r(b)=1$, $g(b)=g'(b)=0$ and
\[
 r(s)=\exp\left(\int_b^s p(t)\,dt\right).
\]
For $b=1$ and $s>1$ we may replace the lower limit in
\eqref{examples:g} by $1$, since $p=0$ on $(0,1)$ and $W(y,0)=0$. Differentiating \eqref{examples:g} and dividing by
$r(s)^{k-1}$ gives
\begin{equation}\label{examples:quadratic}
 p(s)+\frac{s}{2}p(s)^2=G_p(s),
\end{equation}
where
\begin{equation}\label{examples:G}
 G_p(s)=\frac{g'(s)}{r(s)^{k-1}}-\int_b^s
 \left(\frac{r(t)}{r(s)}\right)^{k-1}
 \big[W(s^2-t^2,p(t))+2s^2W_y(s^2-t^2,p(t))\big]\,dt
\end{equation}
and $W_y$ denotes differentiation in the first variable.
The quadratic term comes from the upper limit of integration,
since $W(0,p)=p^2/2$. Conversely, \eqref{examples:quadratic} implies
\eqref{examples:g}, since the two sides of \eqref{examples:g} agree
at $b$ and have the same derivative.

In the first case we get $p(0)=0$. In the second, the right-hand
limit at $1$ must satisfy
\[
 p(1+)+\tfrac12 p(1+)^2=0.
\]
The root $0$ continues the unit sphere. The other root, $-2$,
allows us to turn the cap inward.

\subsection{Existence of the two solutions}\label{sec:iteration}
Given $p$, compute $G_p$ from \eqref{examples:G} and take the root
of \eqref{examples:quadratic} with the desired initial value. This gives
\begin{equation}\label{examples:iterate}
 (Tp)(s)=
 \begin{cases}
 \displaystyle\frac{2G_p(s)}{1+\sqrt{1+2sG_p(s)}} &\text{if } b=0,\\[8pt]
 \displaystyle-\frac{1+\sqrt{1+2sG_p(s)}}{s} &\text{if } b=1.
 \end{cases}
\end{equation}
We show that this is a contraction. To obtain real analytic solutions,
we work on a small complex disk $|s-b|\le h$. We take functions
continuous on the disk, holomorphic in its interior and real on the
real diameter, with the supremum norm. Consider the closed ball of
radius $1/2$ about the constant $0$ if $b=0$ and $-2$ if $b=1$.

For $p,q$ in this ball we claim that, with $C$ depending only on $k$,
\begin{equation}\label{examples:Gbound}
 \|G_p\|_\infty\le Ch,\qquad
 \|G_p-G_q\|_\infty\le Ch\|p-q\|_\infty .
\end{equation}
Indeed, take $t$ on the segment from $b$ to $s$. Then $|s^2-t^2|\le3h$
and $|p(t)|\le5/2$. Thus for small $h$ we have $|(s^2-t^2)p(t)^2|<1/2$.
It follows from \eqref{examples:W} that $W,W_y$ and their derivatives
in the second variable are uniformly bounded there, using the branch
of the power equal to one at $y=0$. Moreover,
\[
 \left(\frac{r(t)}{r(s)}\right)^{k-1}
 =\exp\left((k-1)\int_s^t p(v)\,dv\right)
\]
is bounded, and changes by at most $Ch\|p-q\|_\infty$ when $p$ is
replaced by $q$. Taking $t=b$ gives the same bounds for $r(s)^{1-k}$.
Thus the integrand in \eqref{examples:G} is bounded and changes by at
most $C\|p-q\|_\infty$. Since the path of integration has length
at most $h$ and $|g'(s)|\le3h^2$, this proves \eqref{examples:Gbound}.

In either case the chosen root in \eqref{examples:iterate} is analytic
in $(s,G_p(s))$ near $(b,0)$, with the square root chosen to be
one when $G_p(s)=0$. At $(b,0)$ it equals the center of the ball. Thus for small
$h$, $T$ maps the chosen ball into itself and
$\|Tp-Tq\|_\infty\le Ch\|p-q\|_\infty$. Holomorphy follows by writing
$t=b+v(s-b)$, $0\le v\le1$, in the integrals. Choosing $h$ so that $Ch<1$,
we obtain a fixed point by the contraction mapping theorem. For $b=1$
we use this solution only to the right of $1$.

\section{A strictly convex body with no center of symmetry}\label{sec:no-center}
\begin{proof}[Proof of Theorem~\ref{thm:nocenter}]
Take the solution of \eqref{examples:g} with $g(s)=s^3$ near zero
and put $\rho_K(u)=r(\lambda u_n)$ for sufficiently small $\lambda>0$.
Since $g$ is odd, Lemma~\ref{lem:odd} gives \eqref{examples:goal}.
As $r$ is real analytic and $r(0)=1$, the boundary is real analytic
and $\rho_K\to1$ in $C^2(S^{n-1})$ as $\lambda\to0$.

To see how the radius changes, recall that $p(0)=0$. Hence $p(t)=O(t)$
and \eqref{examples:W} gives $W(s^2-t^2,p(t))=O(t^2)$ for $|t|\le|s|$
near zero. The integral term in \eqref{examples:g}, including the
factor $s$, is therefore $O(s^4)$. It follows that
\begin{equation}\label{examples:cubic}
 r(s)=1+s^3+O(s^4).
\end{equation}
See Figure~\ref{fig:example-cubic}.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=3.45cm,y=1.48cm,>=Stealth,font=\small]
 \draw[->,gray] (-1.16,0)--(1.21,0) node[below] {$u_n$};
 \draw[->,gray] (0,-1.23)--(0,1.30);
 \draw[gray,densely dotted] (-1,0)--(-1,-1)--(0,-1)
                         (1,0)--(1,1)--(0,1);
 \draw[very thick,blue!60!black,domain=0:1,samples=60,variable=\x]
      plot (\x,{\x^3});
 \draw[very thick,orange!82!black,domain=-1:0,samples=60,variable=\x]
      plot (\x,{\x^3});
 \fill[blue!60!black] (1,1) circle (1.45pt);
 \fill[orange!82!black] (-1,-1) circle (1.45pt);
 \node[above] at (-1,0) {$-1$};
 \node[below] at (1,0) {$1$};
 \node[above left] at (0,0) {$0$};
 \node[above,blue!60!black] at (.46,.56) {outward};
 \node[below,orange!82!black] at (-.46,-.56) {inward};
\end{tikzpicture}
\caption{The leading radial displacement in the first example. By
\eqref{examples:cubic}, $(\rho_K(u)-1)/\lambda^3$ tends uniformly to
$u_n^3$. The radius and the tangent plane at the equator are unchanged.}
\label{fig:example-cubic}
\end{figure}

To check strict convexity, consider the function
\[
 x\mapsto\frac{|x|^2}{\rho_K(x/|x|)^2},\qquad x\ne0,
\]
extended by zero at the origin. Its Hessian converges uniformly to
$2I$ on the unit sphere and, by homogeneity, on $\R^n\setminus\{0\}$.
Thus for small $\lambda$ this function is strictly convex on every
line missing the origin. On a line through the origin it is a positive
multiple of the square of the distance to zero on each ray, with
derivative zero at the origin. Hence its unit sublevel set $K$ is
strictly convex.

Since $r(0)=1$ and $r'(0)=0$, the points $\pm e_1$ have outer unit
normals $\pm e_1$, respectively. By strict convexity each is the
unique boundary point with its normal. Reflection in a center of
symmetry would interchange these points. Thus the center would be
the origin, contradicting \eqref{examples:cubic}.
\end{proof}

\section{An origin-symmetric nonconvex star body}\label{sec:two-inward-caps}
\begin{proof}[Proof of Theorem~\ref{thm:nonconvex}]
Keep $r=1$ on $[-1,1]$, use the solution with $g=0$ and $p(1+)=-2$
to the right of $1$, and extend $r$ evenly. For small $\delta>0$ put
\begin{equation}\label{examples:caps}
 \rho_K(u)=r((1+\delta)u_n).
\end{equation}
Since $p=0$ on $(-1,1)$ and $W(y,0)=0$, the right-hand side of
\eqref{examples:g} vanishes on $[0,1+\delta]$ by construction and on
$[-1-\delta,0]$ by symmetry. Thus Lemma~\ref{lem:odd} gives
\eqref{examples:goal} for every $E$.

Put $c=1/(1+\delta)$. The boundary agrees with the unit sphere for
$|u_n|\le c$. On each of the remaining caps the radius decreases
towards the pole, since $r'(1+)=-2$. In particular $K\subset B_2^n$.
The two points
\[
 x_\pm=\pm\sqrt{1-c^2}\,e_1+c e_n
\]
lie on the rim of the upper cap. Their midpoint $c e_n$ lies
outside $K$, since
\[
 \rho_K(e_n)=r(1+\delta)=1-2\delta+O(\delta^2)
 <\frac1{1+\delta}=c
\]
for small $\delta$. Thus $K$ is nonconvex (see Figure~\ref{fig:example-caps}).

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=2.10cm,y=1.26cm,>=Stealth,font=\small]
 \draw[->,gray] (0,-2.36)--(0,.35) node[above] {$Z$};
 \draw[->,gray] (-1.55,0)--(1.65,0) node[right] {$X$};
 \draw[dashed,gray,domain=-1:1,samples=60,variable=\x]
      plot (\x,{-\x*\x});
 \draw[thick,domain=-1.42:-1,samples=30,variable=\x]
      plot (\x,{-\x*\x});
 \draw[thick,domain=1:1.42,samples=30,variable=\x]
      plot (\x,{-\x*\x});
 \draw[very thick,blue!60!black,domain=-1:1,samples=60,variable=\x]
      plot (\x,{\x*\x-2});
 \draw[thick,orange!82!black] (-1,-1)--(1,-1);
 \fill (-1,-1) circle (1.45pt) node[above left] {$x_-$};
 \fill (1,-1) circle (1.45pt) node[above right] {$x_+$};
 \fill[orange!82!black] (0,-1) circle (1.6pt) node[above right] {midpoint};
 \fill[blue!60!black] (0,-2) circle (1.6pt) node[below right] {tip};
\end{tikzpicture}
\caption{A meridian near the north pole in the second example. The
dashed curve is the removed part of the sphere. The new cap passes
below the midpoint of the chord. The drawing shows the limiting
profiles in the coordinates $X=x_1/\sqrt{2\delta}$, $Z=(x_n-1)/\delta$.}
\label{fig:example-caps}
\end{figure}

To see the shape of the cap, write $(1+\delta)u_n=1+\delta q$,
$0\le q\le1$. Then
$u_n=1-\delta(1-q)+O(\delta^2)$ and $\rho_K(u)=1-2\delta q+O(\delta^2)$.
With $x=\rho_K(u)u$ on this meridian the coordinates in
Figure~\ref{fig:example-caps} satisfy $X^2\to1-q$ and $Z\to-1-q$.
Thus the cap tends to $Z=X^2-2$, whereas the sphere tends to $Z=-X^2$.

Finally, $r$ is Lipschitz and $|\nabla u_n|=\sqrt{1-u_n^2}$.
The gradient of $\rho_K$ vanishes on the unchanged part of the sphere.
By \eqref{examples:caps},
\[
 \|\rho_K-1\|_\infty\le C\delta,\qquad
 \|\nabla\rho_K\|_\infty\le C(1+\delta)\sqrt{1-c^2}.
\]
This proves convergence in $W^{1,\infty}(S^{n-1})$ as $\delta\to0$.
\end{proof}

\section{Two origin-symmetric convex bodies}\label{sec:pair}

We turn to the proof of Theorem~\ref{thm:pair}. A differentiable
function on an interval cannot be one-to-one if its derivative
takes both signs. We apply the same idea to the map taking the norm
of a body to the surface areas of its central hyperplane sections.
After eliminating the spherical harmonics of large degree, we shall
compare the signs of two determinants, one at the ball and the
other at a bent cylinder.

\hypersetup{bookmarksdepth=2}
\addtocontents{toc}{\protect\setcounter{tocdepth}{2}}
\subsection{Bending the cylinder}\label{sec:cylinder}
Fix a two-dimensional subspace $E$ of $\R^n$, put $W=E^\perp$ and
write $x=(z,y)\in E\oplus W$, so $x_E=z$ and $x_W=y$.
For an origin-symmetric convex body $K$ we write
$\|x\|_K=\inf\{a>0:x\in aK\}$. Why start with the cylinder $|z|\le1$ in every dimension?
For $\xi_W\ne0$, solving $\langle x,\xi\rangle=0$ for the coordinate
of $y$ along $\xi_W$ gives a section which is the product of a filled
ellipse and $\R^{n-3}$. Thus the boundary of the section has just
one nonzero principal curvature, as in $\R^3$.

\subsubsection*{The meridian}
We describe $K$ by $|z|\le r_K(s)$, where $s=|y|$
ranges from zero to the first zero of the radius $r_K$.
Choose a nonnegative smooth function $b$ with compact support
in $(0,\infty)$ and integral one. For small $\epsilon>0$ put
\[
 \Phi(s)=\int_0^s(s-t)b(t)\,dt,\qquad
 r_K(s)=1-\epsilon\Phi(s),\qquad 0\le s\le s_0,
\]
where $r_0=r_K(s_0)=\sqrt\epsilon\,s_0$. Thus $-r_K''=\epsilon b$,
so the support of $b$ tells us where to bend the cylinder. Since
$0\le\Phi(s)\le s$ and $\Phi$ is nondecreasing, $s_0$ is unique and
\[
 (\sqrt\epsilon+\epsilon)^{-1}\le s_0\le1/\sqrt\epsilon.
\]
Consequently $s_0\to\infty$ and $r_0\to1$. Beyond the support of
$b$, the graph is a straight line of slope $-\epsilon$.
We call the part $0\le s\le s_0$ the \emph{side}.

To obtain the \emph{cap}, continue the graph to the $s$-axis along
the circle with center $(s_0-\epsilon r_0,0)$ and radius
$r_c=r_0\sqrt{1+\epsilon^2}$. At the join the radius vector is
$r_0(\epsilon,1)$, perpendicular to $(1,-\epsilon)$, so the two
pieces are tangent (see Figure~\ref{fig:cylinder}).

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1.5cm,y=1.5cm,>=stealth,font=\small]
\definecolor{sea}{RGB}{0,101,119}
\definecolor{rust}{RGB}{166,63,22}
\pgfmathsetmacro{\xx}{3.35}
\pgfmathsetmacro{\slope}{(2/(\xx+sqrt(\xx*\xx+4*(\xx-1.25))))^2}
\pgfmathsetmacro{\yy}{1-\slope*(\xx-1.25)}
\pgfmathsetmacro{\cc}{\xx-\yy*\slope}
\pgfmathsetmacro{\rad}{\yy*sqrt(1+\slope^2)}
\pgfmathsetmacro{\ang}{atan(1/\slope)}
\draw[->] (-.06,0)--(4.53,0) node[right] {$s$};
\draw[->] (0,-.04)--(0,1.3) node[above] {$r_K$};
\draw[densely dashed,black!55] (0,0)--(\xx,\yy);
\draw[gray] (\cc,0)--(\xx,\yy);
\draw[very thick,sea] (0,1)--(.7,1) .. controls (1.25,1) .. (1.8,{1-.55*\slope})--(\xx,\yy);
\draw[very thick,rust] (\xx,\yy) arc[start angle=\ang,end angle=0,radius=\rad];
\fill (\xx,\yy) circle (.026) node[above right] {$(s_0,r_0)$};
\fill (\cc,0) circle (.024);
\node[sea] at (1.3,1.17) {side};
\node at (2,.18) {$r_K=\sqrt\epsilon\,s$};
\node[rust] at (4.39,.54) {cap};
\node[left] at (0,1) {$1$};
\begin{scope}[shift={(6.45,.58)},scale=.78]
\draw[gray,dashed] (0,0) circle (.88);
\draw[very thick,sea] plot[domain=0:360,samples=145,variable=\a] ({(.88+.046*cos(4*\a))*cos(\a)},{(.88+.046*cos(4*\a))*sin(\a)});
\node at (0,-1.34) {$1+\delta\cos4\phi$};
\end{scope}
\end{tikzpicture}

\caption{The meridian of the bent cylinder and a perturbation with
angular factor $\cos4\phi$ in the plane $E$, where $\phi=\arg z$.
The perturbation in the drawing is exaggerated.}\label{fig:cylinder}
\end{figure}

Since $r_K$ is concave and nonincreasing, the triangle inequality
in $E$ and $W$ shows that $K$ is convex. Its boundary is $C^{1,1}$
and smooth away from the join. Since $r_0\le r_K(s)\le1$ on the
side, $K$ contains the product $\{|z|\le r_0,\ |y|\le s_0\}$
and lies in the original cylinder. Hence
\begin{equation}\label{eq:cylinder-limit}
 |\omega_E|\le\|\omega\|_K\le
 \max\{|\omega_E|/r_0,|\omega_W|/s_0\}
 \longrightarrow |\omega_E|
\end{equation}
uniformly on $S^{n-1}$. We shall use this to rule out congruence.

In Subsection~\ref{sec:bend} we shall choose two functions $b$ and
consider their convex combinations. The estimates as $\epsilon\to0$
are uniform over this family. The letter $C$ denotes a positive
constant which may change from one occurrence to the next.

\subsubsection*{Why we use the fourth harmonic}
Fix an orthonormal basis in $E$ and let $\phi$ be the polar angle
of $z\ne0$. Our body is invariant under $O(E)\times O(W)$, the
group of independent orthogonal transformations of $E$ and $W$.
We shall vary its norm by functions invariant under $O(W)$ and
having angular factor $\cos4\phi$ in $E$. The reason is that
\begin{equation}\label{ortho}
 \int_0^{\pi/2}\cos4\phi\,d\phi
 =\int_0^{\pi/2}\cos^2\phi\cos4\phi\,d\phi=0.
\end{equation}
Indeed, $2\cos^2\phi=1+\cos2\phi$. The factor $\cos2\phi$ would
give only the first cancellation. We need both to eliminate the
contribution of the cap from two integrals in Subsection~\ref{sec:cap}.

\subsection{The first variation of the section areas}\label{sec:variation}

Recall that $\|\omega\|_K=1/\rho_K(\omega)$ on $S^{n-1}$.
Fix $\xi\in S^{n-1}$
and let $H=\xi^\perp$. The first equality in \eqref{examples:section}
holds for any Lipschitz radial function. Taking $k=n-1$ gives
\begin{equation}\label{area}
 |\partial_H(K\cap H)|
 =\int_{S(H)}\rho_K^{n-3}
 \sqrt{\rho_K^2+|\nabla_{S(H)}\rho_K|^2}\,d\omega .
\end{equation}
At points of differentiability on $S^{n-1}$ we have
$\nabla_{S(H)}\rho_K=\nabla\rho_K-\langle\nabla\rho_K,\xi\rangle\xi$,
where $\nabla\rho_K$ is the spherical gradient on $S^{n-1}$.

Let $v$ be a smooth even function on $S^{n-1}$. For small $|\delta|$
define a star body $K_\delta$ by
\[
 \rho_{K_\delta}(\omega)=\frac{1}{\|\omega\|_K+\delta v(\omega)}.
\]
We shall check convexity for the perturbations we use in
Subsection~\ref{sec:exact}.

\begin{lemma}\label{lem:firstvariation}
Suppose $\partial K$ is smooth. Denote by $H_\xi(\omega)$ the sum of
the $n-2$ principal curvatures of $\partial_H(K\cap H)$ at
$\rho_K(\omega)\omega$, taken positive on a sphere. Then
\begin{equation}\label{area-variation}
 -\left.\frac{d}{d\delta}\right|_{\delta=0}
 |\partial_H(K_\delta\cap H)|
 =\int_{S(H)}\rho_K(\omega)^n H_\xi(\omega)v(\omega)\,d\omega .
\end{equation}
\end{lemma}

\begin{proof}
The velocity of $\rho_{K_\delta}(\omega)\omega$ at $\delta=0$ is
$X=-\rho_K^2v\omega$. If $N_\xi$ is the outer unit normal to the
section and $dS$ its boundary area element, then
\[
 \langle N_\xi,\omega\rangle
 =\frac{\rho_K}{\sqrt{\rho_K^2+|\nabla_{S(H)}\rho_K|^2}},
 \qquad
 \langle X,N_\xi\rangle\,dS=-\rho_K^n v\,d\omega
\]
by \eqref{area}. It remains to multiply the normal velocity by
$H_\xi$ and integrate.

Indeed, in an orthonormal tangent basis $\tau_i$, differentiating
the square root of the Gram determinant gives the factor
$\sum_i\langle D_{\tau_i}X,\tau_i\rangle$. For the tangential
component of $X$ this is a divergence, whose integral over the
closed boundary is zero. For the normal component the sum equals
$\langle X,N_\xi\rangle H_\xi$, as claimed.
\end{proof}

For the bodies of Subsection~\ref{sec:cylinder} the same proof works
for almost every $\xi$, also for continuous, piecewise smooth
variations with bounded first derivatives. Differentiate \eqref{area}
under the integral and integrate the tangential divergence on the two
pieces separately. The boundary terms cancel since the pieces have
the same tangent plane at the join and opposite outward conormals.

\subsubsection*{The spherical Radon transform}
As in \cite[Section~4]{RTYZball}, put
\[
 Rv(\xi)=\int_{S(\xi^\perp)}v(\omega)\,d\sigma(\omega).
\]
At the ball, \eqref{area-variation} gives $(n-2)|S^{n-2}|Rv(\xi)$.
In fact, Proposition~\ref{prop:high} and the inverse function theorem
give uniqueness when both norms are sufficiently close to the Euclidean
norm in $H^s$, for any even integer $s>n+5$. For analytic deformations
of the ball see Rusu \cite[Introduction, Theorem~7]{Ru}.

For the bent cylinder let $N=N(\omega)$ be the outer unit normal at
$\rho_K(\omega)\omega$. Off $S(E)\cup S(W)$ it lies in the meridian
plane spanned by $\omega_E,\omega_W$. By symmetry we have
\[
\begin{array}{c|c|c}
 \text{space of directions}&\text{curvature}&\text{multiplicity}\\ \hline
 E\cap\omega_E^\perp &e&1\\
 W\cap\omega_W^\perp &f&n-3\\
 \operatorname{span}\{\omega_E,\omega_W\}\cap N^\perp&g&1
\end{array}
\]
Let $A=e+(n-3)f$ be the sum of the angular curvatures, positive by
Subsection~\ref{sec:cap}. When $\xi\perp\omega$ lies in the meridian
plane, the section retains just the angular directions. Projecting
$N$ onto $\xi^\perp$ gives a vector of length $\langle N,\omega\rangle$,
so $H_\xi=A/\langle N,\omega\rangle$. To make the weight in
\eqref{area-variation} equal to one in this case we replace $v$ by
$a_Kv$ and put
\begin{equation}\label{weight}
 \begin{aligned}
 a_K(\omega)&=\frac{\langle N,\omega\rangle}{A\rho_K(\omega)^n},\\
 M_Kv&=R^{-1}\left[\xi\mapsto\int_{S(\xi^\perp)}
    \frac{\langle N,\omega\rangle}{A}H_\xi(\omega)v(\omega)\,d\sigma(\omega)\right].
 \end{aligned}
\end{equation}
The angular curvatures depend only on the point and its normal,
so $a_K$ is continuous across the join and smooth on either side
with bounded first derivatives. We justify the extension of $M_K$
to even $L^2$ functions below. At the ball $M_{B_2^n}=I$.

\subsubsection*{Reduction to a finite matrix}
The operator $M_K$ commutes with $O(W)$, reflection in $\phi$
and projection onto the fourth harmonic in $\phi$. It therefore
preserves the closed subspace $\mathcal X$ of $L^2(S^{n-1})$ given by
\[
 v(\omega)=v_4(u)\cos4\phi,\qquad
 u=\frac{|\omega_E|^2}{|\omega_W|^2},\qquad \phi=\arg\omega_E.
\]
The values on $S(E)\cup S(W)$ are immaterial.

For an integer $\ell\ge4$ let $P$ be the orthogonal projection onto
the spherical harmonics of degrees at most $\ell$, and put $Q=I-P$.
Both preserve $\mathcal X$. If $QM_KQ$ is invertible on $Q\mathcal X$,
the equation $QM_Kv=0$ determines $Qv=-(QM_KQ)^{-1}QM_KP v$.
Substituting in $PM_Kv=0$ gives $S_KPv=0$, where
\begin{equation}\label{schur}
 S_K=PM_KP-PM_KQ(QM_KQ)^{-1}QM_KP .
\end{equation}
This finite matrix on $P\mathcal X$ is the Schur complement. It
is the identity at the ball. Our goal is to make its determinant
negative by choosing where to bend the cylinder.

\subsubsection*{Two estimates for equatorial averages}
Write $\Delta$ for the spherical Laplacian, $\Lambda=(I-\Delta)^{1/2}$
and $\|v\|_{H^j}=\|\Lambda^j v\|_2$. The spherical Radon transform $R$
annihilates odd functions and maps even $H^j$ isomorphically onto
even $H^{j+(n-2)/2}$ \cite[Lemma~4.3]{Strichartz}. Indeed, on
harmonics of degree $2k$ the multiplier is
$(-1)^k\prod_{i=0}^{k-1}\frac{2i+1}{n-1+2i}$
\cite[Lemma~3.4.7]{Groemer}, of absolute value comparable to
$(1+k)^{-(n-2)/2}$ by Stirling's formula.

\begin{lemma}\label{lem:averages}
Let $m$ be a sufficiently large integer depending only on $n$.
For functions $B,c$ on $S^{n-1}\times S^{n-1}$ and $v$ on $S^{n-1}$,
we have, whenever the right sides are finite,
\begin{equation}\label{gain}
 \begin{aligned}
 \left\|\int_{S(\xi^\perp)}B(\omega,\xi)\,d\sigma(\omega)
 \right\|_{H^{(n-2)/2}}&\le C\|(I-\Delta_\xi)^m B\|_2,\\
 \left\|\int_{S(\xi^\perp)}c(\omega,\xi)v(\omega)\,d\sigma(\omega)
 \right\|_{H^{j+(n-2)/2}}&\le C_j\|c\|_{C^{j+2m}}\|v\|_{H^j}
 \qquad(j=0,1,\ldots).
 \end{aligned}
\end{equation}
Here the first $L^2$ norm on the right is taken on the product of
the spheres. In particular, no derivative in $\omega$ is required
in the first estimate.
\end{lemma}

\begin{proof}
Expand $B=\sum_{k,i}B_{ki}(\omega)Y_{ki}(\xi)$ in an orthonormal
basis of spherical harmonics in $\xi$, where
$-\Delta Y_{ki}=k(k+n-2)Y_{ki}$. Each term averages to
$Y_{ki}RB_{ki}$. By orthogonality,
\[
 \|RB_{ki}\|_{H^{(n-2)/2}}\le C\|B_{ki}\|_2
 \le\frac{C\|(I-\Delta_\xi)^mB\|_2}{(1+k(k+n-2))^m}.
\]
The number of harmonics of degree $k$ and the norms of multiplication
by $Y_{ki}$ on $H^{(n-2)/2}$ grow at most polynomially in $k$, by
Sobolev embedding, the product rule and interpolation. Hence we can
sum for large $m$. The series for $B$ converges in $L^2_\omega H^{2m}_\xi$,
hence in $L^2_\omega C^0_\xi$. Its averages converge in $L^2_\xi$
by Cauchy--Schwarz and interchange of the two vectors in
\cite[formula~(2.1)]{RTYZball}.

For a skew-symmetric matrix $Z$ write
$Z_\omega v=\left.\frac{d}{dt}v(\exp(tZ)\omega)\right|_{t=0}$
and similarly in $\xi$. Rotating the equator gives
\[
 Z_\xi\int_{S(\xi^\perp)}B\,d\sigma(\omega)
 =\int_{S(\xi^\perp)}(Z_\omega+Z_\xi)B\,d\sigma(\omega).
\]
The coordinate rotations at unit speed commute with $\Delta$ and
their squares sum to $\Delta$. Hence the $H^{j+(n-2)/2}$ norm is
equivalent to the sum of the $H^{(n-2)/2}$ norms of all rotation
derivatives through order $j$. Applying the first estimate to
$B=cv$ and its simultaneous rotation derivatives gives the second.
\end{proof}

\subsubsection*{Transferring a derivative}
For $v\in\mathcal X$ we control derivatives along rotations in $E$ and in
$W$. The following identity allows us to use one of these derivatives
even when we differentiate the average in a different direction.

\begin{lemma}\label{lem:transfer}
Let $Y,Z$ be skew-symmetric matrices. Put
$a=\langle\xi,Z\omega\rangle$ and $b_Y=\langle\xi,Y\omega\rangle$.
For a smooth function $B=B(\omega,\xi)$ we have
\begin{equation}\label{rotate}
 Y_\xi\int_{S(\xi^\perp)}aB\,d\sigma(\omega)
 =\int_{S(\xi^\perp)}
 \big(aY_\xi B+b_Y Z_\omega B\big)\,d\sigma(\omega).
\end{equation}
This identity holds weakly if $B$ and $Z_\omega B$ belong to
$L^2_\omega C^1_\xi$.
\end{lemma}

\begin{proof}
First replace the equatorial average by integration on $S^{n-1}$
with a smooth weight $\eta(\langle\omega,\xi\rangle)$. We claim that
\[
 Y_\xi\int_{S^{n-1}}\eta\,a B\,d\sigma(\omega)
 =\int_{S^{n-1}}\eta\,(aY_\xi B+b_YZ_\omega B)\,d\sigma(\omega).
\]
Indeed, add the integral of $Z_\omega(\eta b_Y B)$, which is zero
by rotation invariance, to the left side. The terms involving
$\eta'$ cancel since $Y_\xi\langle\omega,\xi\rangle=-b_Y$ and
$Z_\omega\langle\omega,\xi\rangle=a$. The other terms give the claim
since $Y_\xi a+Z_\omega b_Y=0$.

Now take nonnegative weights of integral one supported where
$|\langle\omega,\xi\rangle|<h$ and let $h\downarrow0$. For the weak
identity, integrate against a smooth test function of $\xi$ and
move $Y_\xi$ onto it. For fixed $\omega$ the weighted averages in
$\xi$ converge to the average over $S(\omega^\perp)$ by continuity.
The stated norms give domination, and interchanging the two vectors
by \cite[formula~(2.1)]{RTYZball} gives \eqref{rotate}.
\end{proof}

\subsubsection*{The fourth harmonic}

\begin{lemma}\label{lem:fourth}
For the bodies constructed in Subsection~\ref{sec:cylinder},
\[
                \|(M_K-I)v\|_{H^1}\le C_\epsilon\|v\|_2,
                \qquad v\in\mathcal X.
\]
For fixed $\epsilon$ this estimate is uniform when $b$ runs over
the convex combinations of two fixed functions, and under the
smoothing in Subsection~\ref{sec:exact}. The operators on $\mathcal X$ depend
continuously on $b$ in operator norm and converge in the same norm
under smoothing. For sufficiently large $\ell$,
$QM_KQ$ is invertible on $Q\mathcal X$ and the sign of $\det(S_K|_{P\mathcal X})$
is independent of $\ell$.
\end{lemma}

\begin{proof}
Denote by $\lambda_E,\lambda_W$ the squared lengths of the projections
of $\xi$ onto the two angular spaces in the table above. Put
$P_0=1-\langle N,\xi\rangle^2$. We claim that
\begin{equation}\label{curv}
\begin{aligned}
 P_0&=\langle N,\omega\rangle^2+
 (1-\langle N,\omega\rangle^2)(\lambda_E+\lambda_W),\\
 H_\xi&=\frac1{\sqrt{P_0}}\left[A+
 \frac{(g-e)\lambda_E+(g-f)\lambda_W}{P_0}\right].
\end{aligned}
\end{equation}
Indeed, the meridian component of $\xi$ is perpendicular to
$\omega$ and has squared length $1-\lambda_E-\lambda_W$. This gives
the first identity. To pass from the tangent space of the body to
that of the section we remove the unit vector
$(\xi-\langle N,\xi\rangle N)/\sqrt{P_0}$. Its normal curvature is
\[
 g+(e-g)\lambda_E/P_0+(f-g)\lambda_W/P_0.
\]
Subtract this from $A+g$ and divide by $\sqrt{P_0}$, the length of
the projection of $N$ onto $\xi^\perp$. This gives the second
identity, since the normal curvature of the section in a unit
direction $\tau$ is $\langle D_\tau N,\tau\rangle/\sqrt{P_0}$.

The choice of $a_K$ in \eqref{weight} now becomes useful. By
\eqref{curv}, the difference
\[
                 \frac{\langle N,\omega\rangle}{A}H_\xi-1
\]
is a sum of multiples of $\lambda_E$ and $\lambda_W$. Indeed, in
the first term rationalize $\langle N,\omega\rangle/\sqrt{P_0}-1$.
The denominators are bounded away from zero for fixed $\epsilon$,
since $P_0\ge\langle N,\omega\rangle^2>0$ and $A$ is continuous and
positive. For \eqref{gain} we can extend these expressions to the
product of spheres using a smooth cutoff where $P_0$ is small.

To apply \eqref{rotate}, observe that
\[
 |\omega_E|^2\lambda_E=\sum_{Z\ {\rm in}\ E}\langle\xi,Z\omega\rangle^2,
 \qquad
 |\omega_W|^2\lambda_W=\sum_{Z\ {\rm in}\ W}\langle\xi,Z\omega\rangle^2,
\]
where the sums run over the coordinate rotations in the indicated
spaces. This follows by expanding the squares. The factors on the
left cause no singularity. Indeed, near $\omega_E=0$ we have
$g-e=O(|\omega_E|^2)$, since the curvatures agree at the axis
and are smooth and even in the signed meridian coordinate there.
Similarly $g-f=O(|\omega_W|^2)$ near $\omega_W=0$ for $n>3$.
For $n=3$, $\lambda_W=0$. At either axis $N=\omega$, so
$1-\langle N,\omega\rangle^2=|N-\langle N,\omega\rangle\omega|^2$
also vanishes to second order.

Thus the difference of the weight from one is a sum of terms
$c_Z(\omega,\xi)\langle\xi,Z\omega\rangle^2$, with bounded
coefficients and bounded derivatives in $\xi$ of every fixed order.
The same bounds hold after applying $Z_\omega$, since these rotations
leave the meridian coordinate fixed. For $v\in\mathcal X$ we also have
$\|Z_\omega v\|_2\le4\|v\|_2$. Apply \eqref{rotate} with
$B=c_Z\langle\xi,Z\omega\rangle v$. No differentiation across the
join occurs. By \eqref{gain}, each rotation derivative of
$R(M_K-I)v$ is therefore bounded in $H^{(n-2)/2}$ by
$C_\epsilon\|v\|_2$, as is the function itself. Hence
\[
 \|R(M_K-I)v\|_{H^{n/2}}\le C_\epsilon\|v\|_2 .
\]
Applying $R^{-1}$ gives the estimate. These bounds are uniform
under the indicated changes in $b$ and under smoothing, since the
norms converge in $C^1$ with bounded second derivatives and smoothly
near the axes. In particular $A$ stays bounded away from zero.

For an even spherical harmonic $Y$, interchange the vectors as
in \cite[formula~(2.1)]{RTYZball}. Then $\langle M_Kv,Y\rangle$
is the integral of $v(\omega)$ against the density
\[
 \int_{S(\omega^\perp)}(R^{-1}Y)(\xi)
 \frac{\langle N,\omega\rangle}{A}H_\xi(\omega)\,d\sigma(\xi).
\]
The curvatures converge off the limiting join, so these densities
converge in $L^2$ by dominated convergence. This gives continuity of
$PM_K$ for fixed $\ell$, hence of $M_K$ on $\mathcal X$ since
$\|Q(M_K-I)|_{\mathcal X}\|_{2\to2}\le C_\epsilon/(1+\ell)$.

Choose $\ell$ so that $\|Q(M_K-I)|_{\mathcal X}\|<1/3$.
Then $QM_KQ$ is invertible on $Q\mathcal X$. For a larger cutoff,
eliminate first the degrees above it and then those between the
two cutoffs. By \eqref{schur} applied to $QM_KQ$, the matrix in
the second step differs from the identity in norm by at most
$1/3+(1/3)^2/(1-1/3)=1/2$. Its determinant is positive, by joining
it to the identity along a line segment. The block determinant
formula thus gives the same sign for the two cutoffs.
\end{proof}

\subsubsection*{An equation with one extra unknown}
To detect a change of sign of $\det(S_K|_{P\mathcal X})$ we allow
a prescribed error in the first variation, multiplied by an unknown
scalar $\gamma$. In Subsection~\ref{sec:bend} we shall see by Cramer's
rule why it suffices to follow the sign of $\gamma$.

Put $e_\psi=(\cos\psi,\sin\psi)$ in $E$. When both projections of
the normal $\xi$ are nonzero, write
\[
 \xi=\frac{(e_\psi,\sqrt p\,\eta_0)}{\sqrt{1+p}},\qquad
 p=\frac{|\xi_W|^2}{|\xi_E|^2},\qquad\eta_0\in S(W).
\]
Choose a smooth function $\chi$ equal to one near $p=0$ and zero
for $p\ge1$. We seek $v\in\mathcal X$ and $\gamma\in\R$ such that
\begin{equation}\label{err}
 \int_{S(\xi^\perp)}\frac{\langle N,\omega\rangle}{A}
 H_\xi(\omega)v(\omega)\,d\sigma(\omega)
 =\gamma\epsilon\frac{|S^{n-3}|}{|S^{n-2}|}
 (1+p)\chi(p)\cos4\psi .
\end{equation}
The factors on the right will cancel in the integration below.
The right side is smooth, since it vanishes near $\xi_E=0$.
Applying $R^{-1}$ and eliminating $Qv$ leaves $\dim(P\mathcal X)$
homogeneous linear equations in $\dim(P\mathcal X)+1$ unknowns. Thus there
is a nonzero solution, necessarily with $v\ne0$. Moreover $M_Kv$
is smooth and $(M_K-I)v\in H^1$ by Lemma~\ref{lem:fourth}. Hence
$v\in H^1$ and $v_4$ is continuous on $(0,\infty)$ by the
one-dimensional Sobolev embedding.

\subsection{Two vanishing moments on the cap}\label{sec:cap}

How can we find $\gamma$ from the variation on the side alone?
The circular shape of the cap allows us to separate its contribution.
The two identities in \eqref{ortho} will then eliminate it.

\subsubsection*{The curvatures of the side and the cap}
Write a boundary point and its outer unit normal as
\[
 \rho_K(\omega)\omega=(r_K(s)e_\phi,s\eta),\qquad
 N=(a e_\phi,b_0\eta),\qquad \eta\in S(W).
\]
Recall that $u=|\omega_E|^2/|\omega_W|^2=r_K(s)^2/s^2$. Thus the join
is at $u=\epsilon$, the side corresponds to $u>\epsilon$ and the cap
to $0<u<\epsilon$. Differentiating the normal as we rotate $e_\phi$
or $\eta$ gives the angular curvatures $e=a/r_K$ and $f=b_0/s$.
We keep this formula for $f$ when $n=3$, although its multiplicity
is zero. The curvature $g$ of the meridian and the normal are given by
\[
\begin{array}{c|c|c}
 & (a,b_0)&g\\ \hline
 \text{side} & (1,-r_K')/\sqrt{1+r_K'^2} & -r_K''/(1+r_K'^2)^{3/2}\\[2pt]
 \text{cap} & (r_K,s-s_0+\epsilon r_0)/r_c & 1/r_c .
\end{array}
\]
In particular, $A=e+(n-3)f>0$ on both pieces.

In addition to $A$ put $G=A+g-e$ and $U=A+g-f$. These are
the sums obtained by omitting one curvature from each group in
turn. When $n=3$ the term involving $U$ will disappear. Put $J=(a+b_0/\sqrt u)^2$, so that
$\langle N,\omega\rangle=\sqrt{Ju/(1+u)}$. On the side we have
\begin{equation}\label{geo}
 \begin{gathered}
 |A-1|+|U-1|+|J-1|\le C\sqrt\epsilon,\qquad 0\le G\le C\epsilon,\\
 G/\epsilon\longrightarrow\Delta\Phi(1/\sqrt u)
 \qquad\text{for each fixed }u>0 .
 \end{gathered}
\end{equation}
Indeed, $|1-r_K|\le\epsilon s\le\sqrt\epsilon$, $|r_K'|\le\epsilon$,
and $\Phi'(s)/s$ is bounded since $\Phi'=0$ near zero. Also
\[
 \frac G\epsilon
 =\frac{b(s)}{(1+r_K'^2)^{3/2}}
   +(n-3)\frac{\Phi'(s)}{s\sqrt{1+r_K'^2}} .
\]
As $s=r_K(s)/\sqrt u\to1/\sqrt u$, we obtain the radial Laplacian
$\Delta\Phi(r)=b(r)+(n-3)\Phi'(r)/r$ in $\R^{n-2}$.

\subsubsection*{Integration over the section}
In the coordinates of \eqref{err} we have
\[
 \xi=\frac{(e_\psi,\sqrt p\,\eta_0)}{\sqrt{1+p}},\qquad
 \omega=\frac{(\sqrt u\,e_\phi,\eta)}{\sqrt{1+u}} .
\]
The condition $\omega\perp\xi$ becomes
$\sqrt u\cos(\phi-\psi)=-\sqrt p\,\langle\eta,\eta_0\rangle$.
Putting
\[
 x=p\langle\eta,\eta_0\rangle^2,\qquad w=1-x/u,
\]
we see that for fixed $\eta$ we need only integrate over $u\ge x$.
For $u>x$ there are two choices of $\phi$, symmetric about $\psi$.
The average of the corresponding values of $\cos4\phi$ equals
\[
 \cos4\psi\cos(4(\phi-\psi))=\cos4\psi\,\mathcal P(x/u),
 \qquad \mathcal P(t)=1-8t(1-t).
\]

The squared lengths of the projections of $\sqrt{1+p}\,\xi$ onto
the two angular spaces and the meridian tangent are $w$, $p-x$ and
$Jx$, respectively. For the last one take the scalar product with
$(-b_0e_\phi,a\eta)$ and use $\omega\perp\xi$. Since their sum is
$(1+p)P_0$, formula \eqref{curv} gives
\[
 H_\xi=\sqrt{1+p}\,L(p,x,u),\qquad
 L(p,x,u)=\frac{Gw+U(p-x)+AJx}{[w+p+(J-1)x]^{3/2}}.
\]

To compute the area element, use coordinates in $E$ with first
vector $e_\psi$. For fixed $\omega_W=\eta/\sqrt{1+u}$, the two
coordinates of $\omega_E$ are
$-\sqrt p\,\langle\omega_W,\eta_0\rangle$ and
$\pm\sqrt{uw/(1+u)}$. The first coordinate stretches length in the
$\eta_0$ direction by $\sqrt{1+p}$. Projecting each hemisphere of
$S(\xi^\perp)$ along the second coordinate multiplies area by the
absolute value of that coordinate. Thus on each hemisphere
\[
 d\omega=\frac{\sqrt{1+p}}{\sqrt{uw/(1+u)}}\,d\omega_W,\qquad
 d\omega_W=\frac{du\,d\eta}{2(1+u)^{n/2}},
\]
where the last equality follows by polar coordinates in $W$.
On the full sphere $S^{n-1}$ we similarly have
$d\omega=d\phi\,d\omega_W$.

Adding the contributions of the two hemispheres in \eqref{err},
we can cancel the common factor
$(1+p)\cos4\psi\,|S^{n-3}|/|S^{n-2}|$ for almost every $\xi$.
Putting
\[
 V(u)=\frac{\sqrt J\,v_4(u)}{A(1+u)^{n/2}}
\]
we obtain, for almost every $p>0$,
\begin{equation}\label{circle}
 \begin{aligned}
 \mathcal A B(p)&=\gamma\epsilon\chi(p),\\
 B(p,x)&=\int_x^\infty
 \frac{\mathcal P(x/u)}{\sqrt{1-x/u}}\,V(u)L(p,x,u)\,du ,
 \end{aligned}
\end{equation}
where $\mathcal A$ denotes averaging in $\eta\in S(W)$, that is,
\[
 \mathcal A B(p)=\int_{S(W)}
 B\bigl(p,p\langle\eta,\eta_0\rangle^2\bigr)\,d\sigma(\eta).
\]
Put $\beta=(n-3)/2$. If $n=3$, then $x=p$, so
$\mathcal A B(p)=B(p,p)$ and $U(p-x)=0$. If $n>3$, integration
in the coordinate $\langle\eta,\eta_0\rangle$ gives
\[
 \mathcal A B(p)=
 \frac{1}{\mathrm B(1/2,\beta)p^{\beta-1/2}}
 \int_0^p (p-x)^{\beta-1}B(p,x)\frac{dx}{\sqrt x},
\]
since $\langle\eta,\eta_0\rangle^2$ has density proportional to
$t^{-1/2}(1-t)^{\beta-1}$ on $(0,1)$. Here
$\mathrm B(a,b)=\int_0^1t^{a-1}(1-t)^{b-1}\,dt$.

\subsubsection*{The contribution of the cap}
On the cap the denominator in $L$ is independent of $u$.
Indeed, the center of the circular arc gives
\[
 \frac a{\sqrt u}-b_0=\frac{s_0-\epsilon r_0}{r_c}
 =\alpha_\epsilon,\qquad
 \sqrt\epsilon\,\alpha_\epsilon
 =\frac{1-\epsilon^{3/2}}{\sqrt{1+\epsilon^2}}<1.
\]
Adding the squares of $a/\sqrt u-b_0$ and $a+b_0/\sqrt u$ gives
$\alpha_\epsilon^2+J=1+1/u$. Hence
$w+p+(J-1)x=1-\alpha_\epsilon^2x+p$.
Also $e=g=1/r_c$, so $G=A$ and $U=A+e-f$.
It follows that the part of $B(p,x)$ coming from the cap is
\begin{equation}\label{cap}
 \frac{B_A(x)}{\sqrt{1-\alpha_\epsilon^2x+p}}+
 \frac{(p-x)B_{e-f}(x)}{(1-\alpha_\epsilon^2x+p)^{3/2}},
\end{equation}
where, for $k=A$ or $e-f$,
\[
 B_k(x)=\int_x^\epsilon
 \frac{\mathcal P(x/u)V(u)k(u)}{\sqrt{1-x/u}}\,du
 \quad(0\le x\le\epsilon),\qquad B_k(x)=0\quad(x>\epsilon).
\]

\begin{lemma}\label{lem:cap}
For $v\in H^1\cap\mathcal X$ the functions $B_k$ are bounded and satisfy
\begin{equation}\label{mom}
 \int_0^\epsilon x^{i-1/2}B_k(x)\,dx=0,\qquad i=0,1,\quad k=A,e-f .
\end{equation}
Moreover, $B_A$ determines $V$ on the cap and
$\|B_{e-f}\|_\infty\le C\|B_A\|_\infty$ for all sufficiently
small $\epsilon$.
\end{lemma}

\begin{proof}
Near $S(W)$ the polar radius in $E$ is $\sqrt{u/(1+u)}$. The
radial and angular derivatives of $v_4(u)\cos4\phi$ in $H^1$ give
\[
 \int_0^\epsilon\left(u|v_4'(u)|^2+|v_4(u)|^2/u\right)\,du<\infty .
\]
Thus $(v_4^2)'$ is integrable by Cauchy--Schwarz, and $v_4^2$ tends
to zero at zero by the second term. Since $J\le1+1/u$, the
integrand defining $B_k(x)$ is bounded by a constant, depending
on $\epsilon$ and $v$, times $(u-x)^{-1/2}$. This proves boundedness
and justifies interchanging the integrals in \eqref{mom}.
For $i=0,1$ the inner integral vanishes by \eqref{ortho}. Indeed,
putting $x=u\cos^2\phi$ gives
\[
 \int_0^u\frac{x^{i-1/2}\mathcal P(x/u)}{\sqrt{1-x/u}}\,dx
 =2u^{i+1/2}\int_0^{\pi/2}\cos^{2i}\phi\cos4\phi\,d\phi=0 .
\]

We next recover a primitive of $\sqrt u\,V(u)A(u)$ from $B_A$.
Integrating against the same square root once more, we get
\[
 B_0(x)=\frac1\pi\int_x^\epsilon\frac{B_A(t)}{\sqrt{t-x}}\,dt
 =\int_x^\epsilon \sqrt u\,V(u)A(u)\big[3(x/u)^2-2x/u\big]\,du .
\]
Indeed, after interchanging the integrals and putting
$t=x+(u-x)\sin^2\theta$, we average $\mathcal P(t/u)$ over
$0\le\theta\le\pi/2$. The averages of $\sin^2\theta$ and
$\sin^4\theta$ are $1/2$ and $3/8$. To remove the polynomial factor,
observe that
\[
 \int_x^\epsilon \sqrt u\,V(u)A(u)\,du
 =B_0(x)-2\int_x^\epsilon B_0(y)\frac{dy}{y}
         -\frac6x\int_0^x B_0(y)\,dy .
\]
Indeed, substituting for $B_0$, the coefficient of $\sqrt u\,V(u)A(u)$
for $u\ge x$, with $z=x/u$, is
\[
 3z^2-2z-2\int_z^1(3t-2)\,dt-
 \frac6z\int_0^z(3t^2-2t)\,dt=1.
\]
For $u<x$ it is zero since $\int_0^1(3t^2-2t)\,dt=0$.
Thus $B_A$ determines $V$. By \eqref{mom}, $B_0(0)=0$. Subtracting
the kernels at $x$ and zero gives
$|B_0(x)|\le4\sqrt x\,\|B_A\|_\infty/\pi$. Consequently
\[
 \sup_{0<x\le\epsilon}\left|\int_x^\epsilon \sqrt u\,V(u)A(u)\,du\right|
 \le C\sqrt\epsilon\,\|B_A\|_\infty .
\]

Finally, put
\[
 m=\frac{e-f}{A}
   =\frac{\alpha_\epsilon}{\alpha_\epsilon+(n-2)b_0}.
\]
Then $0\le m\le1$ and $|m'|\le C/\epsilon$. Indeed, differentiating
$b_0^2+u(\alpha_\epsilon+b_0)^2=1$ gives
\[
 |b_0'|=\frac{(\alpha_\epsilon+b_0)^2}
 {2\sqrt{1+(1-\alpha_\epsilon^2)u}}\le C\epsilon^{-3/2},
\]
since $\epsilon\alpha_\epsilon^2<1$ and $0\le u\le\epsilon$.
Now $\sqrt\epsilon\,\alpha_\epsilon\to1$ gives the bound for $m'$.
In $B_{e-f}(x)-m(x)B_A(x)$ the factor multiplying
$\sqrt u\,V(u)A(u)$ is
\[
 \frac{(m(u)-m(x))\mathcal P(x/u)}{\sqrt{u-x}} .
\]
It vanishes at $u=x$ and its derivative in $u$ is bounded by
$C/(\epsilon\sqrt{u-x})$, since $(u-x)x/u^2\le1$. Integration
by parts and the preceding bound on the primitive give
$|B_{e-f}(x)-m(x)B_A(x)|\le C\|B_A\|_\infty$, as desired.
\end{proof}

\subsection{The variation on the side of the cylinder}\label{sec:side}

We shall use \eqref{mom} to determine the limit of $\gamma$ as
$\epsilon\to0$. There is one difficulty. As the cylinder becomes
longer, a variation of fixed size might tend to zero on each
bounded part of the side. We shall see why this cannot happen.

On the side put $r=s/r_K=1/\sqrt u$ and write
\[
 q(r)=r^{-n}V(1/r^2)
     =\frac{\sqrt J\,v_4(1/r^2)}{A(1+r^2)^{n/2}},
 \qquad 0<r\le1/\sqrt\epsilon .
\]
Extend $q$ by zero beyond the join. On the straight cylinder $r_K=1$
we have $r=s$, and $q(r)\cos4\phi$ is the normal speed for the
variation of the norm in the direction $-a_Kv$. Indeed, on the
straight cylinder $A=1$, $\langle N,\omega\rangle=1/\rho_K$ and
$\rho_K^2a_Kv\langle N,\omega\rangle=v/\rho_K^n=q(r)\cos4\phi$.

Since \eqref{err} is homogeneous in $(v,\gamma)$, we may normalize
a nonzero solution by requiring that
\begin{equation}\label{norm}
 \|v\|_{L^2(r\le1)}+
 \sup_{\epsilon\le u\le1}\frac{|v_4(u)|}{(1+u)^{n/2}}
 +\epsilon^{-1}\|B_A\|_\infty+|\gamma|=1.
\end{equation}
The $L^2$ norm is taken on $\{u\ge1\}$ and that of $B_A$ on $[0,\epsilon]$.
Indeed, if the left-hand side were zero, $v$ would vanish on the
side and, by Lemma~\ref{lem:cap}, also on the cap.

By \eqref{geo} and the formula for spherical measure in
Subsection~\ref{sec:cap}, the first two terms in \eqref{norm} give
\[
 |V(u)|\le C\quad(\epsilon\le u\le1),\qquad
 \int_1^\infty |V(u)|^2(1+u)^{n/2}\,du\le C.
\]
In particular, $\int_\epsilon^\infty|V(u)|\,du\le C$ and, by
Cauchy--Schwarz, $\int_M^\infty|V(u)|\,du\to0$ as $M\to\infty$,
uniformly in $\epsilon$.

\begin{proposition}\label{prop:limits}
For any sequence $\epsilon\to0$ and solutions of \eqref{err} satisfying
\eqref{norm}, there is a subsequence along which $q$ converges locally
uniformly on $(0,\infty)$ to a nonzero function $q_*$. Along this
subsequence $v$ converges locally in $L^2$ off $S(W)$, and
$V\mathbf{1}_{u\ge\epsilon}$ converges in $L^1(0,\infty)$, where
$\mathbf 1$ denotes the indicator function.
We have $|q_*(r)|\le C r^{-n}$ for $r\ge1$ and
\begin{equation}\label{limits}
 \begin{gathered}
 \int_0^\infty q_*(r)r^{n-3}\,dr=0,\qquad
 \gamma\longrightarrow 2I_b(q_*),\\
 I_b(q)=\int_0^\infty q(r)\Delta\Phi(r)r^{n-3}\,dr .
 \end{gathered}
\end{equation}
The same conclusions hold for convex combinations of two fixed bends,
after passage to a subsequence for which the coefficients converge.
In this case $b$ in \eqref{limits} is the limiting bend.
\end{proposition}

We first prove compactness on bounded parts of the side. To obtain
\eqref{limits} we use sections with $p<\epsilon$. Finally we use
$p>\epsilon$ to prove that $q_*$ is nonzero.

\subsubsection*{Compactness on bounded parts of the side}

Fix $M\ge1$. We need the $H^1$ estimate of Lemma~\ref{lem:fourth}
on $r\le M$ with a constant independent of $\epsilon$. Let $\chi_0$
be smooth with $\chi_0(t^2/(1+t^2))$ equal to one for $0\le t\le M$
and zero for $t\ge M+1$. Put
\[
 \chi_i(\omega)=\chi_0(|\omega_W|^2),\qquad
 \chi_o(\xi)=\chi_0(|\xi_E|^2).
\]
These are cutoffs in $r$ and $1/\sqrt p$, respectively. Why use
two cutoffs? For $\omega\perp\xi$ we have
\[
 |\xi_E|^2-|\omega_W|^2
 =|\omega_E|^2\lambda_E-|\omega_W|^2\lambda_W,
\]
since $\langle\omega_E,\xi_E\rangle^2=\langle\omega_W,\xi_W\rangle^2$.
Multiplying by the divided difference of $\chi_0$ shows that
$\chi_o-\chi_i$ is a sum of smooth multiples of
$\langle\xi,Z\omega\rangle^2$ for coordinate rotations $Z$ in $E$ or $W$.

Let $\zeta$ be a smooth cutoff equal to one for $r\le M+2$
and zero for $r\ge M+3$. By the proof of Lemma~\ref{lem:fourth},
\[
 \chi_o R M_K(\zeta v)=R(\chi_i v)+Rh,\qquad
 \|h\|_{H^1}\le C_M .
\]
Indeed, $\zeta\chi_i=\chi_i$, and subtracting the two weights
again gives multiples of $\langle\xi,Z\omega\rangle^2$. Their
coefficients are uniformly smooth on $r\le M+3$ for small $\epsilon$,
and $\|\zeta v\|_2\le C_M$ by \eqref{norm}.

By \eqref{err}, $\chi_o R M_Kv$ is uniformly smooth. It remains
to check this for $\chi_o R M_K((1-\zeta)v)$. On its domain of
integration $u\le(M+2)^{-2}<(M+1)^{-2}\le p$.
For $n=3$ the contribution is zero, since $x=p$ and $x\le u$.
For $n>3$ we verify smoothness in $\xi$, even at $\xi_E=0$.

Put $a=\xi_E/|\xi_W|$, $t=|a|^2=1/p$ and $\tau=\langle a,e_\phi\rangle^2$.
Integrate first in $x$ from $0$ to $u$ and put $x=u\cos^2(\phi-\psi)$.
Then $tx=u\tau$, $tw=t-\tau$ and $|dx|/\sqrt{x(1-x/u)}=2\sqrt u\,|d\phi|$.
Undoing the angular average in Subsection~\ref{sec:cap} gives, up to
a constant and the cutoff $\chi_o$, the integral of
\[
 (1+t)(1-u\tau)^{\beta-1}
 \frac{G(t-\tau)+U(1-u\tau)+AJu\tau}
 {[1+t-\tau+(J-1)u\tau]^{3/2}}
\]
against $(1-\zeta)\sqrt u\,V(u)\cos4\phi\,du\,d\phi$ over
$0<u<(M+2)^{-2}$, $0\le\phi<2\pi$.
On the side all derivatives in $a$ of fixed order are bounded
uniformly, since $u\tau\le(M+1)^2/(M+2)^2<1$ and \eqref{geo}
holds. We then use $\int_\epsilon^\infty|V|\,du\le C$.

On the cap put the factor $A$ into the measure. In the remaining
expression the denominator has base $1+t-\alpha_\epsilon^2u\tau
\ge1$, and the numerator of the fraction becomes
\[
 1+t-\alpha_\epsilon^2u\tau+\frac{e-f}{A}(1-u\tau).
\]
Hence the coefficient and each of its $a$ derivatives are bounded,
with $u$ derivatives bounded by $C_M/\epsilon$, by the estimate for
$((e-f)/A)'$ in Lemma~\ref{lem:cap}. Integrating by parts against
the primitive of $\sqrt u\,V(u)A(u)$ estimated there gives the bound
$C_M\sqrt\epsilon\|B_A\|_\infty$. This proves uniform smoothness,
including at $a=0$.

Applying $R^{-1}$ gives the $H^1$ bound on $\chi_i v$. By compactness
and a diagonal argument, $v$ converges locally in $L^2$ off $S(W)$
along a subsequence. On compact subintervals of $(0,\infty)$ the
density in $r$ is bounded above and below by positive constants.
Thus the one-dimensional $H^1$ bound gives uniform convergence of
the profiles there, hence of $q$ by \eqref{geo}. The bounds before
Proposition~\ref{prop:limits} give the asserted decay and $L^1$ convergence.

\subsubsection*{Recovering the diagonal term}

In $\R^3$ the average $\mathcal A B(p)$ is just $B(p,p)$. To
recover this term in higher dimensions we differentiate in $p$.
When $n$ is even we first integrate once to make the exponent of
$p-x$ an integer.

\begin{lemma}\label{lem:abel}
Let $n>3$ and put $j_0=\lceil\beta\rceil$. Suppose $\mathcal A B(p)=c$ for
$0<p<p_0$ and $B(p,x)$ has continuous derivatives through order $j_0$
in its first argument on $0\le x\le p<p_0$. Then
\begin{equation}\label{product}
\begin{aligned}
 c=B(p,p)&+\sqrt p\sum_{j=1}^{j_0}\binom{j_0}{j}
 \int_0^p\frac{(p-x)^{j-1}}{(j-1)!}\\
 &\qquad\times\int_0^1
 \frac{\partial^j}{\partial p^j}B(x+\tau(p-x),x)\,d\nu_\beta(\tau)
 \frac{dx}{\sqrt x}.
\end{aligned}
\end{equation}
Here $\nu_\beta$ is unit mass at one if $\beta=j_0$. Otherwise $j_0-\beta=1/2$
and $d\nu_\beta(\tau)=\tau^{\beta-1}(1-\tau)^{-1/2}\,d\tau/\mathrm B(\beta,1/2)$.
For $n=3$ we use \eqref{product} with $j_0=0$.
\end{lemma}

\begin{proof}
By the formula for $\mathcal A$,
\[
 \int_0^p(p-x)^{\beta-1}[B(p,x)-c]\,\frac{dx}{\sqrt x}=0 .
\]
When $\beta=j_0-1/2$, replace $p$ by $s$ and integrate against
$ds/\sqrt{p-s}$ for $0<s<p$. Interchanging the integrals and
putting $s=x+\tau(p-x)$ gives, after division by a constant,
\[
 \int_0^p\frac{(p-x)^{j_0-1}}{(j_0-1)!}
 \int_0^1 [B(x+\tau(p-x),x)-c]\,d\nu_\beta(\tau)\frac{dx}{\sqrt x}=0.
\]
Indeed, $(s-x)^{\beta-1}ds/\sqrt{p-s}=
(p-x)^{j_0-1}\tau^{\beta-1}d\tau/\sqrt{1-\tau}$. For $\beta=j_0$ the displayed
identity holds directly.
Differentiate $j_0$ times. Only the last differentiation produces
a boundary term, $(B(p,p)-c)/\sqrt p$. The product rule gives
the remaining terms of \eqref{product}.
\end{proof}

For fixed $\epsilon$ these differentiations affect only $L$, whose
denominator is bounded away from zero for bounded $p$. The singularity
at $u=x$ is integrable by Lemma~\ref{lem:cap} and continuity of $v_4$
away from zero. The tail is controlled by $\int_1^\infty |V|$.
Thus \eqref{circle} holds for every $p>0$ by continuity, and
\eqref{product} applies with $c=\gamma\epsilon$ for small $p$.

\subsubsection*{The equation for small $p$}

In \eqref{product} we separate the cap, the part of the side where
$u\ge2p$ and the remaining part where $\epsilon\le u\le2p$.
Only the last part presents a difficulty, owing to the singularity
at $u=p$ in $B(p,p)$. The change of variables $t=1/p$, $y=1/u$
turns this term into a convolution. For positive arguments put
\[
 k(v)=\frac{1}{\sqrt v(1+v)^{3/2}},\qquad
 Z(y)=\frac{v_4(1/y)}{(1+1/y)^{n/2}}\,\mathbf{1}_{[1,1/\epsilon]}(y).
\]
Extend $Z$ by zero to the real line. By \eqref{norm}, $|Z|\le1$.
We have $\int_0^\infty k(v)\,dv=2$ by differentiating
$2\sqrt{v/(1+v)}$. Write
$(k*Z)(t)=\int_0^\infty k(v)Z(t-v)\,dv$.
\begin{lemma}\label{lem:expansion}
For sufficiently small $p$ and $\epsilon$, we have
\begin{equation}\label{mainid}
 \gamma\epsilon=
 \frac{B_A(p)}{\sqrt{1+(1-\alpha_\epsilon^2)p}}
 +\int_\epsilon^\infty V(u)[G(u)+(n-2)p]\,du
 +p(k*Z)(1/p)+E(p),
\end{equation}
where we omit the first term for $p>\epsilon$ and the remainder $E$ satisfies
\begin{equation}\label{error}
 E(p)=o(p+\epsilon)\quad (p>0),\qquad p E'(p)=o(1)\quad(p>\epsilon)
\end{equation}
as $p,\epsilon\to0$.
\end{lemma}

For $p=\epsilon y$, $0<y<1$, the convolution tends to zero.
Dividing by $\epsilon$ leaves an affine function of $y$ whose
coefficients we find from \eqref{mom}. For $p>\epsilon$ the cap
disappears and the derivative estimate will exclude the zero limit.
In the proof $s=x+\tau(p-x)$, so
$\partial_p^j L(s,x,u)=\tau^j\partial_1^j L(s,x,u)$, where
$\partial_1$ acts on the first argument.

\begin{proof}
\emph{The cap.} The first term in \eqref{mainid} is the contribution
of the cap to $B(p,p)$. In the remaining terms of \eqref{product},
absorb $p^j$ into the derivative, leaving a weight bounded by
$C\,dx/\sqrt{px}$. Put $h=1-\alpha_\epsilon^2 x+x\ge1-x/\epsilon+x$
for $x\le\min(p,\epsilon)$. Since
$1-\alpha_\epsilon^2x+s=h+\tau(p-x)\ge\max(h,\tau p)$,
the $j$th derivative in $p$ of \eqref{cap} evaluated at $(s,x)$,
multiplied by $p^j$, is bounded for $j\ge1$ by
\[
 C\epsilon h^{-1/2}\min(1,p/h).
\]
Indeed, $\|B_A\|_\infty+\|B_{e-f}\|_\infty\le C\epsilon$ and each
differentiation gives a factor $\tau$ and an extra denominator,
using also $s-x\le h+\tau(p-x)$. Putting $x=\epsilon y$ we obtain
the bound
\[
 C\epsilon\sqrt{\epsilon/p}\int_0^1
 \frac{\min(1,p/(1-y))}{\sqrt{y(1-y)}}\,dy\le C\epsilon^{3/2}
\]
by splitting at $1-y=p$. For $p>\epsilon$ the integration ends at
$\epsilon$. One more differentiation gives at most an extra factor
$C/p$, by the same estimate.

\smallskip
\noindent\emph{The side with $u\ge\max(2p,\epsilon)$.}
Here $w\ge1/2$, so the first two terms of the kernel suffice. By
\eqref{geo}, uniformly for $0\le x\le s\le p$,
\[
 \frac{\mathcal P(x/u)L(s,x,u)}{\sqrt w}
 =G+s+O\big((\epsilon+p)(p/u+p)+p\sqrt\epsilon\big).
\]
Indeed $Gw=G+O(\epsilon p/u)$, $U(s-x)+AJx=s+O(p\sqrt\epsilon)$
and the remaining factors are $1+O(p/u+p)$. The first $s$ derivative
is $1+O(p/u+p+\sqrt\epsilon)$ and higher derivatives are bounded.
Thus the error above bounds the error in \eqref{product} as well,
since the $j$th derivative occurs with a factor $p^j$.
Its integral against $|V|$ is $o(\epsilon+p)$, since
$\int_{\max(2p,\epsilon)}^\infty |V(u)|\,du/u\le C(1+|\log p|)$.

The terms $G+s$ in \eqref{product} give $G+(n-2)p$. Indeed, the
diagonal gives $G+p$ and only $j=1$ adds a term, namely
$2pj_0\int\tau\,d\nu_\beta=2p\beta$ when $n>3$. Extending the resulting
integral down to $\epsilon$ adds $O(p(p+\epsilon))$.
For $p>\epsilon$ the derivative of the diagonal kernel is bounded
by $C(1+(G+p)/u)\le C$. The derivatives of the integral terms are
bounded by the product rule in \eqref{product}, and the moving
endpoint $2p$ contributes $O(p)$. This gives \eqref{error} on
this part of the side.

\smallskip
\noindent\emph{The diagonal $x=p$ on the remaining side $\epsilon\le u\le2p$.}
Only $u\ge p$ contributes. Put $y=1/u$, $v=t-y$.
Then $w=v/t$, $w+Jp=(v+J)/t$, and the numerator of $L(p,p,u)$ is
$(Gv+AJ)/t$. The contribution is therefore
\[
 p\int_0^{t/2} k(v)Z(t-v)\,a(t-v,v)\,dv,\qquad
 a(y,v)=\mathcal P(y/t)(t/y)^2
 \left(\frac{J(1+v)}{J+v}\right)^{3/2}
 \left(1+\frac{Gv}{AJ}\right),\quad t=y+v,
\]
where $A,G,J$ are evaluated at $u=1/y$ and the integrand
is taken to be zero off the support interval of $Z$. For $v\le y\le1/\epsilon$
we have $a(y,0)=1$, $|a|\le C$ and
$|\partial_v a|\le C(1/y+\sqrt\epsilon)$ by \eqref{geo}.
We can therefore replace $a$ by one and extend the integration to
$t$ with an $o(1)$ error in the integral and its $t$ derivative. For
the first claim use $y\ge t/2$, the mean value theorem for each fixed
$v$, and integrability of $k$. For the derivative, integrate in $y$
and keep $y$ fixed when differentiating. The kernel $k(v)(a-1)$
tends to zero at $v=0$, and
\[
 |\partial_v[k(v)(a(y,v)-1)]|
 \le C(2/t+\sqrt\epsilon)\big(k(v)+v|k'(v)|\big)
\]
on the interval in question. The last factor is integrable and the
boundary term at $y=t/2$ is $O(t^{-2})$.
The integral beyond $t/2$ costs $O(1/t)$ and its derivative $O(1/t^2)$
by the same substitution. These errors satisfy \eqref{error} since
$p\partial_p[p\,h(1/p)]=p h(t)-h'(t)$.

\smallskip
\noindent\emph{The integral terms on $\epsilon\le u\le2p$.}
Here $n>3$ and $j\ge1$. The cancellation we need follows from
\begin{equation}\label{eq:mass}
 \int_0^\infty\frac{H\,dw}{\sqrt w(w+H)^{3/2}}=2,\qquad H>0.
\end{equation}
Indeed, put $w=Hv$ and recall that $\int_0^\infty k=2$.
In \eqref{product} set
\[
 x=u(1-w),\quad H=\tau p+(1-\tau)u,\quad s=H-(1-\tau)uw .
\]
Apart from constants and $V(u)$, we integrate $p^j\partial_p^j L(s,x,u)$
against
\[
 \sqrt{u/p}\,\mathcal P(1-w)(1-x/p)^{j-1}
 \frac{dw}{\sqrt{w(1-w)}},\qquad 0<w<1,\quad x\le p .
\]

We explain why we may replace $L$ by $H/(w+H)^{3/2}$.
Since $u/2\le H\le2p$ and $G=O(u)$, the numerator and the base of
the denominator of $L$ differ from $H$ and $w+H$, respectively,
by $O(H(w+\sqrt\epsilon))$, using \eqref{geo}. Both are affine in $p$
at fixed $u,w,\tau$, with slopes $U\tau$ and $\tau$. Thus, since
$\tau p\le H$, differentiation gives
\[
 \left|p^j\partial_p^j\left(L(s,x,u)-\frac H{(w+H)^{3/2}}\right)\right|
 \le C_j(w+\sqrt\epsilon)\frac H{(w+H)^{3/2}} .
\]
On $w\le1/2$ the smooth factors multiplying $dw/\sqrt w$ can
likewise be replaced by their values at zero with error $O(w)$.
These errors integrate to $o(1)$ uniformly. Indeed, the mass in
\eqref{eq:mass} above any $a>0$ is at most $H/a$. For $w\ge1/2$
both the original integral and the replacement extended to infinity
are $O(p)$.

If $u\le p$, the resulting integral is zero by differentiating
\eqref{eq:mass} $j$ times at fixed $u,\tau$. If $u>p$, its
lower limit is $1-p/u$. Since $|p^j\partial_p^j[H/(w+H)^{3/2}]|\le C_j H/(w+H)^{3/2}$
by $\tau p\le H$, the integral is bounded and tends to zero for
fixed $u/p>1$.
Since $V$ is bounded here, integration in $\tau$ and $u/p$ gives
$o(p)$ for the full contribution.

One more derivative at fixed $x,u$ costs a factor $C/p$ in the
bounds, hence gives $O(1)$ after integration in $u$. The moving
endpoint $2p$ contributes $O(1)$. Only $j=1$ gives a boundary term
at $x=p$. With $w=1-p/u$ its absolute value is at most
\[
 C\int_p^{2p}\frac{du}{\sqrt w(w+p)^{3/2}}
 \le C p\int_0^{1/2}\frac{dw}{\sqrt w(w+p)^{3/2}}\le C
\]
by \eqref{eq:mass}. This proves \eqref{error}.
\end{proof}

\subsubsection*{Taking the two moments}
Pass to a further subsequence with $\gamma\to\gamma_*$.
Put $m_*=\int_0^\infty q_*(r)r^{n-3}\,dr$. Since $V(u)\,du$
corresponds to $2q(r)r^{n-3}\,dr$ in reverse order, for
$p=\epsilon y$, $0<y<1$, the integral in \eqref{mainid} divided
by $\epsilon$ tends to $2I_b(q_*)+2(n-2)y\,m_*$ by \eqref{geo} and
$L^1$ convergence. Indeed $G/\epsilon$ is uniformly bounded and
converges pointwise to $\Delta\Phi(1/\sqrt u)$. The convolution tends to zero since $Z(t-v)=0$
for $t-v>1/\epsilon$, so it only uses $v\ge(1-y)t$. As $\epsilon \alpha_\epsilon^2\to1$, this gives
\[
 \frac{B_A(\epsilon y)}{\epsilon}\longrightarrow
 \sqrt{1-y}\,[\gamma_*-2I_b(q_*)-2(n-2)y\,m_*].
\]
Now \eqref{mom} gives
\[
 \int_0^1 y^{i-1/2}\frac{B_A(\epsilon y)}{\epsilon}\,dy=0,
 \qquad i=0,1.
\]
Since the quotient is bounded by one, we can pass to the limit.
The affine function in brackets is orthogonal to $1,y$, hence to
itself, with weight $\sqrt{(1-y)/y}$.
It vanishes, proving \eqref{limits}. In fact
$\|B_A\|_\infty/\epsilon\to0$. Convergence is uniform away from $y=1$
by the same tail bound. Near one the square root in \eqref{mainid}
gives a bound $C\sqrt{1-y+o(1)}$ for the quotient.

\subsubsection*{Why the limit is nonzero}
Suppose $q_*=0$. Then $\gamma\to0$, $\|B_A\|_\infty/\epsilon\to0$
and $\|v\|_{L^2(r\le1)}\to0$. Only the supremum in \eqref{norm}
can remain. After a change of sign we can choose $1<t_\epsilon<1/\epsilon$
with $Z(t_\epsilon)\to1$ and $Z(t_\epsilon)\ge Z(y)$ for all
$y\le t_\epsilon$. Indeed, first choose a point where $Z$ is close
to one and then maximize $Z$ between $1$ and this point.
Local convergence gives $t_\epsilon\to\infty$.

At $t=t_\epsilon$ the cap is absent, so \eqref{mainid} gives
\[
 (k*Z)(t)=\gamma\epsilon t
 -\int_\epsilon^\infty V(u)\big(tG(u)+n-2\big)\,du-tE(1/t).
\]
Both $(k*Z)(t)$ and $(k*Z)'(t)$ tend to zero, since $\epsilon t\le1$,
$\int_\epsilon^\infty|V|\to0$, $G=O(\epsilon)$ and
$\partial_t[tE(1/t)]=E(p)-pE'(p)=o(1)$ by \eqref{error}.

We now use the fact that $k$ decreases. Fix $\epsilon$ and subtract
the constant $Z(t)$ in both convolutions. Changing variables gives
\begin{align*}
 (k*Z)(t)-(k*Z)(t-h)
 &=\int_0^h k(v)\big(Z(t-v)-Z(t)\big)\,dv\\
 &\quad+\int_h^\infty [k(v-h)-k(v)]\big(Z(t)-Z(t-v)\big)\,dv .
\end{align*}
The first integral is $o(h)$, since $Z$ is locally $H^1$ near $t$
and $|Z(t-v)-Z(t)|\le\sqrt v\,\|Z'\|_{L^2(t-v,t)}=o(\sqrt v)$.
The second integrand is nonnegative. For $h<v<M$ we have
$k(v-h)-k(v)\ge h k(v)/(2M)$, since $-k'(v)\ge k(v)/(2v)$.
Divide by $h$ and let $h\downarrow0$. Using $\int_0^\infty k=2$
and $|Z|\le1$ to include the tail, we obtain
\[
 0\le 2Z(t)-(k*Z)(t)
 \le 2M(k*Z)'(t)+2\int_M^\infty k(v)\,dv .
\]
Letting $\epsilon\to0$ and then $M\to\infty$ gives a contradiction,
since the left-hand difference tends to $2$.
This completes the proof of Proposition~\ref{prop:limits}.

\subsection{Where to bend the cylinder}\label{sec:bend}

The two identities in \eqref{limits} have different roles. The first
forces a change of sign. The second tells us where to place the
support of $b$ to obtain either sign of $\gamma$. We first need to
know that changing $b$ leaves the limiting function unchanged up to
a constant factor.

\subsubsection*{The limiting shape of the variation}
\begin{lemma}\label{lem:limit-shape}
Any two limit functions $q_*$ obtained in Proposition~\ref{prop:limits}
are proportional, regardless of the choice of $b$.
\end{lemma}

\begin{proof}
Pass to the limit in \eqref{circle} for fixed $p>0$.
The right side tends to zero. The cap contribution also tends to
zero by \eqref{cap}, Lemma~\ref{lem:cap} and \eqref{norm}, since
$1-\alpha_\epsilon^2x+p\ge p$ on the cap. On the side, \eqref{geo}
and the definition of $q$ give
\[
 L(p,x,u)\longrightarrow\frac{p}{(1-x/u+p)^{3/2}},\qquad
 V(u)\longrightarrow u^{-n/2}q_*(1/\sqrt u).
\]
The two limits above are uniform on compact intervals of $u>0$ for
$0\le x\le\min(u,p)$. The factor $L$ is bounded by a constant
depending on $p$. The remaining singularity causes no difficulty, since
\[
 \int_x^\delta\frac{du}{\sqrt{1-x/u}}
 \le2\sqrt{\delta(\delta-x)}\le2\delta\qquad(0\le x\le\delta).
\]
Here we use the uniform bound on $V$ for $\epsilon\le u\le1$.
For $u\ge 2p$ the square root in the denominator is bounded away
from zero and we use the uniform $L^1$ tail estimate for $V$.

Set $t=1/p$ and use polar coordinates $y=r\eta$ in $W$ with
$r=1/\sqrt u$ and $y_1=\langle y,\eta_0\rangle$.
Then $x/u=y_1^2/t$ and in reverse order
$u^{-n/2}\,du=2r^{n-3}\,dr$. Thus the average over $\eta$
and the integral in $u$ combine into a single integral over $W$.
Recalling $k(v)=1/(\sqrt v(1+v)^{3/2})$, we obtain
\[
 \int_{\{|y_1|<\sqrt t\}} \mathcal P(y_1^2/t)\,
       k(t-y_1^2)\,q_*(|y|)\,dy=0.
\]
Indeed the factors other than $\mathcal P$ and $q_*$ give
$2t\,k(t-y_1^2)/|S^{n-3}|$ before cancelling the constant.
This formula also holds for $n=3$, when $W$ is a line.

We now take the Laplace transform in $t$. This will give a
differential equation independent of the bend. For $z>0$ put
\[
 f(z)=\int_W e^{-zy_1^2}q_*(|y|)\,dy,\qquad
 \widehat{k}(z)=\int_0^\infty e^{-zv}k(v)\,dv .
\]
Multiply the integral over $\{|y_1|<\sqrt t\}$ by $t^2e^{-zt}$ and integrate in $t$.
For $v=t-y_1^2$ we have
$t^2\mathcal P(y_1^2/t)=y_1^4-6y_1^2v+v^2$.
The three terms therefore give
\[
 \widehat{k}\,f''-6\widehat{k}'f'+\widehat{k}''f=0 .
\]
Fubini's theorem and differentiation under the integral are justified
by the exponential factors, since $k$ is integrable and
$\int_W|q_*(|y|)|\,dy<\infty$ by the $L^1$ convergence in
Proposition~\ref{prop:limits}.

By \eqref{limits}, $f(0)=0$. Since $q_*(r)=O(r^{-n})$ at infinity
and $\dim W=n-2$, we have $\int_W|y|\,|q_*(|y|)|\,dy<\infty$.
Consequently, as $z\downarrow0$,
\[
 \frac{f(z)}{\sqrt z}\longrightarrow0,\qquad
 \sqrt z\,f'(z)\longrightarrow0.
\]
Indeed, both $(1-e^{-zy_1^2})/\sqrt z$ and
$\sqrt z\,y_1^2 e^{-zy_1^2}$ tend to zero and are bounded by $|y|$.
It follows that the Wronskian $\mathcal W=f_1f_2'-f_1'f_2$ of two
such solutions tends to zero. The differential equation gives
$\mathcal W'=6(\widehat{k}'/\widehat{k})\mathcal W$.
Thus $\mathcal W/\widehat{k}^6$ is constant and, since $\widehat{k}(0)=2$,
this constant is zero. Hence the solutions are linearly dependent.

Finally, $f$ determines $q_*$. Indeed, $f$ is the Laplace transform
of the image of $q_*(|y|)\,dy$ under $y\mapsto y_1^2$. It determines
this finite signed measure by uniqueness of the Laplace transform,
hence also the image under $y\mapsto y_1$ by evenness. Taking
the Fourier transform of the latter gives the Fourier transform
of $q_*(|y|)$ on the line spanned by $\eta_0$. By rotation
invariance this determines it everywhere, proving the assertion.
\end{proof}

\subsubsection*{Changing the sign}
\begin{proposition}\label{prop:negative}
For every sufficiently small $\epsilon>0$ we can choose $b$ in
Subsection~\ref{sec:cylinder} so that $\det(S_K|_{P\mathcal X})<0$
for all sufficiently large cutoffs $\ell$.
\end{proposition}

\begin{proof}
Fix a nonzero limit $q_0$ from Proposition~\ref{prop:limits}.
Using $\Phi'(r)=\int_0^r b(t)\,dt$ in \eqref{limits} and
interchanging the integrals gives
\[
 I_b(q_0)=\int_0^\infty b(t)\kappa(t)\,dt,\qquad
 \kappa(t)=t^{n-3}q_0(t)+(n-3)\int_t^\infty q_0(r)r^{n-4}\,dr .
\]
A second application of Fubini's theorem gives
\[
 \int_0^\infty\kappa(t)\,dt
 =(n-2)\int_0^\infty q_0(r)r^{n-3}\,dr=0 .
\]
If $\kappa$ vanished identically, its formula would make $q_0$
differentiable on $(0,\infty)$ and yield
$0=\kappa'(t)=t^{n-3}q_0'(t)$. Decay at infinity would then
imply $q_0=0$. Thus the continuous function $\kappa$ takes both
signs. Choose smooth nonnegative functions $b_+,b_-$ of integral
one, with compact supports in $\{\kappa>0\}$ and $\{\kappa<0\}$,
respectively. Join them by convex combinations.

We claim that for all sufficiently small $\epsilon$, every nonzero
solution of \eqref{err} satisfies $I_{b_+}(q)\ne0$ along the whole
path. Moreover, $\gamma I_{b_+}(q)$ is positive at $b_+$ and
negative at $b_-$. Otherwise take a sequence of exceptions,
normalize by \eqref{norm} and apply Proposition~\ref{prop:limits}.
By Lemma~\ref{lem:limit-shape} the limit is $q_*=c q_0$, $c\ne0$.
By $L^1$ convergence in that proposition and \eqref{limits},
\[
 I_{b_+}(q)\longrightarrow c I_{b_+}(q_0),\qquad
 \gamma I_{b_+}(q)\longrightarrow 2c^2 I_b(q_0)I_{b_+}(q_0).
\]
These limits prove both assertions.

Fix such an $\epsilon$ and add the equation $I_{b_+}(q)=1$ to
\eqref{err}. Apply $R^{-1}$ to \eqref{err} and eliminate $Qv$
as in \eqref{schur}, taking $\ell$ large enough for the whole path.
We obtain a square system in $(Pv,\gamma)$ with right side $(0,1)$
and upper left block $S_K|_{P\mathcal X}$. Its matrix $\mathbb B$
is invertible by the first assertion. It varies continuously with
$b$ by Lemma~\ref{lem:fourth}. Indeed, for fixed $\epsilon$ the
additional equation integrates $q$ over a compact subinterval of
$(0,\infty)$, since $\Phi'$ for $b_+$ vanishes near zero and $q$
vanishes beyond the join.

Cramer's rule now gives
\[
                 \gamma=\frac{\det(S_K|_{P\mathcal X})}{\det\mathbb B}.
\]
The denominator never vanishes and $\gamma$ has opposite signs at the
two endpoints. Thus the numerator is negative at one of them, and
remains negative for larger $\ell$ by Lemma~\ref{lem:fourth}.
\end{proof}

\subsection{From the first variation to equal surface areas}\label{sec:exact}

At the ball $S_K$ is the identity. By Proposition~\ref{prop:negative}
we can choose a bent cylinder $K$ for which the determinant on
$P\mathcal X$ is negative. We shall now use this change of sign to
obtain equality of the section areas.

\subsubsection*{A path of convex bodies}
We first replace $K$ by a smooth body $K_*$ with norm
\[
 \|x\|_{K_*}=\int_{SO(n)}\|Ux\|_K\,d\mu_\delta(U)+\delta|x|.
\]
Choose a smooth probability density for $\mu_\delta$ with respect
to Haar measure, depending only on $\sum_{i,j}(U_{ij}-I_{ij})^2$
and supported where this sum is less than $\delta^2$. Conjugation
invariance preserves the $O(E)\times O(W)$ symmetry.
Since $\|\cdot\|_K$ is $C^{1,1}$ on the sphere, the norms converge
in $C^1$ with bounded second derivatives and smoothly off the join.
By Lemma~\ref{lem:fourth}, for small $\delta$ we still have
$\det(S_{K_*}|_{P\mathcal X})<0$ for all sufficiently large $\ell$.

Join the two norms by
\[
 \|x\|_{K_t}=(1-t)|x|+t\|x\|_{K_*},\qquad 0\le t\le1 .
\]
For $\omega\in S^{n-1}$ the Euclidean Hessian of
$\|\cdot\|_{K_t}$ restricted to $\omega^\perp$ is bounded below
by $(1-t+t\delta)I$, since the integral of norms is convex.

\subsubsection*{Spherical harmonics of large degree}

In solving the linearized equation we considered only functions
with angular factor $\cos4\phi$. Even the square of this factor
involves two other orders, since $2\cos^24\phi=1+\cos8\phi$.
Thus we need the following result on the whole space of even functions.

\begin{proposition}\label{prop:high}
Let $s>n+5$ be an even integer. The map
\[
 \|\cdot\|_K\longmapsto
 R^{-1}\left[\xi\mapsto
       |\partial_{\xi^\perp}(K\cap\xi^\perp)|\right]
\]
is continuously differentiable in a neighborhood of the path
$\|\cdot\|_{K_t}$ in the even subspace of $H^s$, with values in
the same space. For all sufficiently large $\ell$, $QM_{K_t}Q$
is invertible on the even subspace of $QH^j$ for $j=0,s$,
uniformly in $t$. The two inverses agree on $QH^s$.
\end{proposition}

\begin{proof}
\emph{Differentiability.}
Taking reciprocals is smooth on positive functions in $H^s$.
By Taylor's formula, density and the mapping property of $R^{-1}$,
it suffices to bound \eqref{area} and its first two variations
locally in $H^{s+(n-2)/2}$ for variations of $H^s$ norm at most one.

As in Lemma~\ref{lem:averages}, differentiate up to $s$ times by
simultaneous rotations of $\omega,\xi$. This amounts to rotating
$\rho_K$ and the variations.
A derivative of order $s+1$ can occur only when all $s$ derivatives
fall on one function under a gradient. Integrate that gradient by
parts on $S(\xi^\perp)$. This lowers the order of that factor to
$s$ and leaves the others of order at most two.

Now at most one factor has order greater than $s/2+1$. We estimate
it in $L^2$ and the others in $L^\infty$ by the embedding
$H^s\subset C^{s/2+1}$. The first estimate in \eqref{gain} applies,
since differentiation in $\xi$ with $\omega$ fixed acts only on
the geometric coefficients. Indeed, the tangent projection
$I-\omega\otimes\omega-\xi\otimes\xi$ extends to the product of
spheres, and the square root in \eqref{area} is bounded away from
zero. This proves the required bounds.

\smallskip
\noindent\emph{Products of weights.}
We next explain how the positivity of the weight in \eqref{weight}
can be used after applying $R^{-1}$. For a smooth real function
$c$ even in each variable put
\[
 M(c)v=R^{-1}\left[\xi\mapsto
 \int_{S(\xi^\perp)}c(\omega,\xi)v(\omega)\,d\sigma(\omega)\right].
\]
Write $\equiv$ for equality up to a compact operator on even $L^2$.
We claim that
\[
 M(c_1c_2)\equiv M(c_1)M(c_2),\qquad M(c)^*\equiv M(c),
\]
where $*$ denotes the $L^2$ adjoint.

Recall that $\Lambda=(I-\Delta)^{1/2}$. For $j=2,s$,
\[
 \Lambda^j M(c)\Lambda^{-j}\equiv M(c).
\]
Indeed, $\Lambda^j$ is a polynomial of degree $j$ in the coordinate
rotations. Commuting a rotation with $M(c)$ differentiates only
$c$, by rotation invariance. Thus the commutator with $\Lambda^j$
has at most $j-1$ derivatives on the input. After composition with
$\Lambda^{-j}$ it maps $L^2$ into $H^1$ by \eqref{gain} and hence
is compact on $L^2$.

It suffices to consider two kinds of factors. If $f$ depends only
on $\omega$, $M(f)$ is multiplication by $f$ and
$M(cf)=M(c)M(f)$. For $a=\langle\xi,Z\omega\rangle$ with $Z$
skew-symmetric we have
\[
 M(ca^2)\equiv M(c)(-Z_\omega^2\Lambda^{-2}) .
\]
Indeed, apply \eqref{rotate} twice with the same coordinate
rotation $Y$ in $\xi$, once for each factor $a$. The only term
with two derivatives on $v$ has integrand
$c\langle\xi,Y\omega\rangle^2 Z_\omega^2v$. Summing over $Y$
and using $\sum_Y\langle\xi,Y\omega\rangle^2=1$ for $\xi\perp\omega$
gives
\[
 \Delta M(ca^2)v=M(c)Z_\omega^2v+\text{terms of lower order}.
\]
Here $\Delta$ commutes with $R^{-1}$. The remaining terms
have at most one input or output derivative and map $H^2$ into
$H^1$ by \eqref{gain}. Now replace $v$ by $\Lambda^{-2}v$ and
use $\Delta=I-\Lambda^2$ and the preceding commutator formula.

Both multiplication by $f$ and $-Z_\omega^2\Lambda^{-2}$ are
self-adjoint, since $Z_\omega$ is skew-adjoint and commutes with
$\Delta$. Applying the two rules in either order shows that the
operators for any two factors commute up to a compact operator.
These factors generate all polynomials even in each variable on
perpendicular pairs. Indeed,
\[
 \xi_i=\sum_j\omega_j(\xi_i\omega_j-\xi_j\omega_i),
\]
so in a product $\xi_i\xi_k$ we can express the products of the
parentheses as linear combinations of squares by polarization.
This proves both claims for polynomials. Approximation in $C^{2m}$
on the product of spheres, preserving evenness, and \eqref{gain}
give the claims for smooth weights.

\smallskip
\noindent\emph{Invertibility.}
The Hessian bound gives positive curvature for every section of
$K_t$, so the weight $c_t=\langle N,\omega\rangle H_\xi(\omega)/A$
is positive. It is smooth even at the axes. Indeed, the normal
curvature of a level surface is the second derivative in a unit
tangent direction divided by the gradient length. In an angular
direction the numerator is $h'(r)/r$ for the norm as a function
of the corresponding radius. As $h$ is smooth and even,
$h'(r)/r=\int_0^1 h''(\tau r)\,d\tau$ extends smoothly through zero.

Choose $\delta_0>0$ smaller than the minimum of $c_t$ over all
$t$ and all perpendicular pairs. The function $\sqrt{c_t-\delta_0}$
extends smoothly and evenly to all pairs by projecting $\xi$ onto
$\omega^\perp$, normalizing and using a smooth cutoff near
$\langle\omega,\xi\rangle=0$. Since $M(1)=I$, the identities
just proved give, for $j=0,s$,
\[
 \Lambda^j M_{K_t}\Lambda^{-j}
 =\delta_0 I+M(\sqrt{c_t-\delta_0})^*M(\sqrt{c_t-\delta_0})+K_{t,j},
\]
where $K_{t,j}$ is compact and depends continuously on $t$ in
operator norm by \eqref{gain}. As $\ell\to\infty$, $Q$ tends
strongly to zero. Hence $\|QK_{t,j}Q\|<\delta_0/2$ for large
$\ell$, by finite rank approximation and compactness of $[0,1]$.
Consequently, for $v\in QL^2$,
\[
 \langle Q\Lambda^j M_{K_t}\Lambda^{-j}Qv,v\rangle
 \ge(\delta_0/2)\|v\|_2^2 .
\]
The range is closed by this estimate and dense since the adjoint
satisfies the same estimate. As $Q$ commutes with $\Lambda$, this
proves invertibility in both spaces. The inverses agree by
uniqueness in $QL^2$.
\end{proof}

\subsubsection*{The finite-dimensional equation}
Fix $\ell$ as in Proposition~\ref{prop:high}, large enough that
$\det(S_{K_*}|_{P\mathcal X})<0$. For small even $v\in H^s$ put
\[
 \|\omega\|_L=\|\omega\|_{K_t}+a_{K_t}(\omega)v(\omega).
\]
This defines a norm. Indeed, by Sobolev embedding the perturbation
is small in $C^2$, uniformly in $t$. The homogeneous extension is
positive off zero and its Hessian is positive definite on $\omega^\perp$
and zero in the radial direction. This gives convexity on lines
missing zero, and evenness gives it on lines through zero.

To compare $L$ and $K_t$ put
\[
 \mathcal T_t(v)=\frac1{|S^{n-2}|}R^{-1}\left[\xi\mapsto
 |\partial_{\xi^\perp}(K_t\cap\xi^\perp)|
 -|\partial_{\xi^\perp}(L\cap\xi^\perp)|\right].
\]
Then $\mathcal T_t(0)=0$ and $D\mathcal T_t(0)=M_{K_t}$ by \eqref{area-variation}
and \eqref{weight}. A nonzero solution of $\mathcal T_t(v)=0$ gives
$L\ne K_t$, since $a_{K_t}>0$. Applying $R$ gives equality of
the section areas almost everywhere and hence everywhere by continuity.

Write $v=z+y$, $z=Pv$, $y=Qv$. By Proposition~\ref{prop:high}
and the implicit function theorem, $Q\mathcal T_t(z+y)=0$ has a
unique small solution $y=y_t(z)$, continuously differentiable in
$t,z$ with $y_t(0)=0$. Compactness of $[0,1]$ and uniqueness give
a common neighborhood. It remains to solve
\[
 \Psi_t(z)=P\mathcal T_t(z+y_t(z))=0,\qquad D\Psi_t(0)=S_{K_t}.
\]
Indeed, differentiation gives $Dy_t(0)=-(QM_{K_t}Q)^{-1}QM_{K_t}P$,
and the last equality follows from \eqref{schur}.

\subsubsection*{Choosing the symmetries}
We know the sign of just one block of $D\Psi_1(0)$. First choose
$t_1<1$ so close to one that the determinant on $P\mathcal X$ is
still negative and $D\Psi_{t_1}(0)$ is invertible. This is possible
since $\det S_{K_t}$ is real analytic and equals one at zero.
Indeed, the norm depends linearly on $t$, so the level surface
formulas above give analytic dependence of $c_t$ in each $C^k$ norm.
Now use \eqref{gain}, \eqref{schur} and analyticity of inversion.

The maps $\mathcal T_t,P,Q$ commute with all rotations and reflections
in $E$ and $W$. By uniqueness so do $y_t$ and $\Psi_t$.
Restrict $z$ to functions invariant under $O(W)$, the reflection
$\phi\mapsto-\phi$ and a quarter turn in $E$. The remaining terms
are $v_j(u)\cos(j\phi)$ with $j=0,4,8,\ldots$ and $j\le\ell$.
The derivative at zero preserves each order separately by rotation
and reflection invariance.

If the determinant on the block of order zero is negative at
$t_1$, take the functions independent of $\phi$. Otherwise let $k$
be the largest order with negative determinant. Such an order exists
since the determinant for order four is negative. Impose invariance
under rotation by $2\pi/k$. This leaves only orders $0,k,2k,\ldots$,
and only the block of order $k$ has negative determinant.
In either case the chosen space is preserved by $\Psi_t$ and the
determinant on it is negative at $t_1$.

\subsubsection*{Existence of a nonzero solution}
On the chosen space, zero is an isolated solution at both endpoints.
For each sufficiently small $r>0$ the Brouwer degrees on
$\{\|z\|_2<r\}$ at $t=0,t_1$ are the signs of the corresponding
determinants, $1$ and $-1$. By homotopy invariance
\cite[Ch.~1]{Deimling} we must have $\Psi_t(z)=0$ for some
$\|z\|_2=r$ and $0<t<t_1$. By the implicit function theorem near
the endpoints, all such $t$ lie in a fixed compact subinterval of
$(0,t_1)$ for small $r$.

Take $v=z+y_t(z)$. Since $Pv=z\ne0$, the bodies $K_t$ and $L$
are distinct and their corresponding sections have equal surface areas.

\subsubsection*{Why the two bodies are noncongruent}
By the choice of the space and the uniqueness of $y_t(z)$, both
norms are invariant under $O(W)$ and a quarter turn in $E$.
Their spherical harmonic components of degree two are therefore
multiples of $Y(\omega)=|\omega_E|^2-2/n$. Indeed, the corresponding
quadratic forms have trace zero, are scalar on $E$ and $W$,
and have no mixed terms.

For the bent cylinder this multiple is positive for small $\epsilon$.
Indeed, $\int_{S^{n-1}}|\omega_E|^2\,d\sigma(\omega)=2/n$ by symmetry.
Thus \eqref{eq:cylinder-limit} gives
\[
 \int_{S^{n-1}}\|\omega\|_K Y(\omega)\,d\sigma(\omega)
 \longrightarrow
 \int_{S^{n-1}}\big(|\omega_E|-\sqrt{2/n}\big)Y(\omega)\,d\sigma(\omega)>0,
\]
since the two factors have the same sign. This persists under
smoothing and for $K_t$ when $t>0$. On the compact subinterval
above the coefficient is bounded away from zero, so it is positive
also for $L$ when $r$ is small. Neither body is a ball.

Any isometry taking $K_t$ to $L$ fixes their common center and is
therefore orthogonal. Since harmonic projection commutes with
orthogonal maps, it must preserve $S(E)$, the maximum set of both
degree-two components. It then preserves $E$ and $W$, hence $K_t$,
a contradiction. This proves Theorem~\ref{thm:pair}.\hfill$\square$

\hypersetup{bookmarksdepth=1}
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\subsection*{AI Declaration} A.~Zvavitch thanks OpenAI for providing him with free access
to ChatGPT for Academic Researchers during the revision of
this paper. The authors used ChatGPT to explore possible proof strategies,
develop the proofs, test their ideas, check their mathematical
arguments, and improve the exposition.

\end{document}